\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array,microtype,xcolor,enumitem,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered=true]{hyperref}
\definecolor{marine}{HTML}{12304B}\definecolor{teal}{HTML}{096359}\definecolor{rust}{HTML}{934526}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={Ordinary windows and independent Brauer thresholds},pdfauthor={Aditya Bhattad},
  pdfsubject={Ordinarity of Galois representations, coniveau and pole tests, and prescribed Brauer--Manin thresholds}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.4ex plus -1ex minus -.2ex}{1.4ex plus .2ex}{\normalfont\Large\bfseries\color{marine}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2ex plus -1ex minus -.2ex}{1ex plus .2ex}{\normalfont\large\bfseries\color{teal}}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{0pt}{1.5ex plus .5ex minus .2ex}{-.8em}{\normalfont\bfseries\color{teal}}}
\makeatother
\setlist{itemsep=.25em,topsep=.2em,leftmargin=1.7em}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{hypothesis}{Hypothesis}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}\newcommand{\A}{\mathbb A}\newcommand{\PP}{\mathbb P}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\cA}{\mathcal A}\newcommand{\cC}{\mathcal C}\newcommand{\cD}{\mathcal D}
\newcommand{\cG}{\mathcal G}\newcommand{\cH}{\mathcal H}\newcommand{\cJ}{\mathcal J}
\newcommand{\cN}{\mathcal N}\newcommand{\cO}{\mathcal O}\newcommand{\cP}{\mathcal P}\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}\newcommand{\cT}{\mathcal T}\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\Lie}{\operatorname{Lie}}\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\End}{\operatorname{End}}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\GL}{\operatorname{GL}}\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Br}{\operatorname{Br}}\newcommand{\Res}{\operatorname{Res}}\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Ind}{\operatorname{Ind}}\newcommand{\Frob}{\operatorname{Frob}}\newcommand{\tr}{\operatorname{tr}}
\newcommand{\inv}{\operatorname{inv}}\newcommand{\cores}{\operatorname{cores}}
\newcommand{\CH}{\operatorname{CH}}\newcommand{\Hdg}{\operatorname{Hdg}}
\newcommand{\alg}{\mathrm{alg}}\newcommand{\der}{\mathrm{der}}
\newcommand{\et}{\mathrm{\acute et}}\newcommand{\eps}{\varepsilon}
\newcommand{\pair}[2]{\langle #1,#2\rangle}

\newcommand{\atc}[3]{\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/#1/paper.tex\#L#2}{#3}}
\newcommand{\src}[2]{\href{#1}{#2}}
\newcommand{\repourl}{https://github.com/pissedmf/ordinary-windows-brauer-thresholds}
\newcommand{\repo}[1]{\href{\repourl/blob/main/#1}{\texttt{#1}}}
\newcommand{\inp}[1]{\href{\repourl/blob/main/inputs/#1}{\texttt{#1}}}

\begin{document}
\thispagestyle{plain}
{\color{marine}\huge\bfseries Ordinary windows and\\[2pt] independent Brauer thresholds\par}
\medskip
{\color{teal}\large Ordinarity of Galois representations, coniveau and pole tests,\\ and prescribed Brauer--Manin thresholds\par}
\medskip
{\sffamily\bfseries Aditya Bhattad}\enspace {\small\sffamily \quad$\cdot$\quad 4 January 2027 \quad$\cdot$\quad \href{\repourl}{code and source notes}}\par
\smallskip
{\small\sffamily\color{teal}Research, exposition and Lean formalization by Grok 5 in Grok Build}

\begin{abstract}\noindent
We study two groups of questions in arithmetic geometry. Assuming statements from recent preprints on the arithmetic tensor curve and on gamma factors, we show that every sufficiently late interval $[x,Cx]$, for a fixed $C$, contains a positive proportion of primes at which finitely many geometric Galois representations are simultaneously ordinary. The same primes serve every tensor construction on these representations, and the Hodge cocharacter is recovered as the largest Newton cocharacter. With fewer inputs, the Newton cocharacter lies below the Hodge cocharacter in the integral dominance order, which gives ordinarity for minuscule monodromy. We also deduce algebraic type at infinity from algebraic Satake data when the non-algebraic freedom is carried by Hecke characters, analyse coniveau tests with a fixed probe, and compute pole costs of rational approximants to formal projectors on curves. Independently, for an arbitrary Galois extension of $\mathbb{Q}$ of odd degree we determine which triples of thresholds for local solubility, survival under the Brauer--Manin obstruction and rational points occur over a fixed fundamental group: the Brauer threshold may be any nested monotone condition. Variants realize arbitrary monotone Boolean conditions in infinite towers, separate the ordinary and étale Brauer--Manin tests, and prescribe the index on all subfields. Several results depend on preprints and on unpublished notes distributed with this paper. An accompanying Lean development checks their algebraic, combinatorial and arithmetic core.
\end{abstract}

\section{Introduction}\label{sec:intro}

This paper develops two lines of inquiry begun in the unpublished manuscripts \cite{p2,p3} and continued in \cite{adv,thr}, all of which are distributed with it. The first line, called Paper II below, compares numerical data read off Euler factors with Hodge-theoretic and geometric data. The second, called Paper III, asks how freely local solubility, survival under the Brauer--Manin obstruction and the existence of rational points can be prescribed over the subfields of a Galois extension, on varieties sharing one arithmetic fundamental group. We take up the priorities listed at the end of \cite{adv} and several questions left open in \cite{p2,p3}. The two lines are independent of each other.

By ATC we mean the series of preprints \emph{The arithmetic tensor curve} \cite{v,vi,vii,viii,x,xvii}.

\subsection*{Weights, ordinarity and coniveau}

\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=1.6em]
\item \textbf{Ordinary primes in bounded windows} (Theorem~\ref{thm:abundant}). Paper II \cite{p2} found infinitely many primes of ordinary reduction; \cite{adv} reached positive lower logarithmic density and asked for a window of bounded logarithmic length. Combining the weight theorem of \cite{p2} with a denominator lemma of ATC XVII, we get a positive proportion of ordinary primes in \emph{every} late interval \([x,Cx]\), simultaneously for finitely many geometric Galois representations over number fields, at all places and all coefficient embeddings. In particular the lower natural density is positive.
\item \textbf{Whole tensor categories} (Theorem~\ref{thm:tannaka}, Corollary~\ref{cor:max}). On one such set of primes every representation generated by a given one under tensor operations is ordinary. The Hodge cocharacter at each embedding is recovered from Frobenius data as the largest Newton cocharacter.
\item \textbf{Without the external input} (Theorem~\ref{thm:kottwitz}, Corollary~\ref{cor:minuscule}). Using ATC alone, the Newton cocharacter lies below the Hodge cocharacter in the integral dominance order on an abundant set. This gives ordinarity whenever each Hodge cocharacter is minuscule on each simple factor, a strictly larger range than the abelian-type range treated before, and marks the exact limit of integrality arguments.
\item \textbf{From arithmetic to algebraic type} (Theorems~\ref{thm:convA}--\ref{thm:convC}). Algebraic Satake data force algebraic type at infinity whenever the non-algebraic freedom is carried by Hecke characters, also when these sit inside nonabelian constituents. For arbitrary cuspidal representations the corresponding statement about frequencies reduces to adjoint representations of simple groups, which remains open.
\item \textbf{Coniveau probes below the maximum} (Theorems~\ref{thm:probe}--\ref{thm:lefprobe}). When the coniveau in the elliptic test of \cite{p2} is lowered, the test splits into a strict version and a trace version. Exactness of the trace version one step down is equivalent to a case of the generalized Hodge conjecture. For divisor-generated correspondences on abelian varieties both versions are computed completely, and the strict version gains a step only for determinant classes in Albert type III.
\item \textbf{The second Smith pole} (Theorems~\ref{thm:s2}, \ref{thm:slope}). For the transverse jets of \cite{adv} with entry cost \(\tfrac23N\), the cost \(s_2\) used by the minor criterion is \(\tfrac43N\) for the constructed approximants and at least \(N\) for all approximants, so that criterion never applies at large order. Inside any fixed étale algebra the least cost has slope exactly \(m/(m+1)\), where \(m\) is the dimension of a Galois module attached to the seed.
\end{enumerate}

\subsection*{Thresholds over a fixed fundamental group}

\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=1.6em,resume]
\item \textbf{Brauer thresholds without a distinguished prime} (Theorem~\ref{thm:brauer}). The three nested thresholds of \cite{adv,thr} (local solubility, survival under étale Brauer--Manin, rational points) required a prime inert throughout the tower. For an arbitrary Galois extension \(K/\Q\) of odd degree we determine exactly which triples of data occur over its subfields: the local threshold must be locally determined, as before, but the Brauer threshold may be \emph{any} nested monotone condition. The mechanism is a parity condition on one quaternion class spread over places attached to generators of a subgroup, carried by a restriction of scalars. The construction is unconditional.
\item \textbf{Disjunctions in infinite towers} (Theorem~\ref{thm:tower}). Over all layers of a possibly infinite tower, the Brauer threshold above a single base point can be an arbitrary monotone Boolean function of local conditions of the form ``some place above \(v_i\) is large enough''. The local threshold above one base point expresses only conjunctions.
\item \textbf{A fourth stage} (Theorem~\ref{thm:four}). In a product ambient the ordinary and étale Brauer--Manin sets agree over a rational base point. Twisting a pair of Châtelet surfaces along a double cover of the base separates them, so that local solubility, ordinary survival, étale survival and rational points can begin at four prescribed layers of the cyclotomic tower.
\item \textbf{Prescribed indices} (Theorems~\ref{thm:gadget}, \ref{thm:index}, Corollary~\ref{cor:hidden}). Every pattern of indices on the subfields of a finite Galois extension compatible with pullback and pushforward of zero-cycles is realized by an everywhere locally soluble variety over a fixed fundamental group. The hidden pair of \cite{p3} can have indices \(1\) and \(5\).
\item \textbf{A limit on relative symmetries} (Theorem~\ref{thm:flat}). On a surface finite over a product of hyperbolic curves, every nonzero correspondence over the base acts nontrivially on holomorphic \(2\)-forms, with an explicit bound that grows along towers of covers. This removes one family of candidate approaches to the open finite flat surface problem.
\end{enumerate}

\subsection*{Status of the inputs}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.36\linewidth}>{\raggedright\arraybackslash}p{.6\linewidth}@{}}
\toprule
Result & Depends on\\
\midrule
\endhead
\S\S\ref{sec:ordinary}--\ref{sec:group} & ATC V, VI, XVII (Lemma 9.2) and the bounded gamma shifts \cite{gln} used in \cite[Theorem 1]{p2}; Corollary~\ref{cor:aut} also ATC VII, VIII\\
\S\ref{sec:free} & ATC V, VI, XVII only\\
Theorem~\ref{thm:convA} & classical, except the general trace statement, which uses Schanuel's conjecture \cite{schanuel}\\
Theorems~\ref{thm:convB}, \ref{thm:convC} & ATC VII, VIII, X; Theorem~\ref{thm:convB}(b) also uses \cite{schanuel}\\
\S\ref{sec:probe} & classical, except Theorem~\ref{thm:probeB}, which assumes the Lefschetz standard conjecture\\
\S\ref{sec:poles} & classical; the geometric reading of Theorem~\ref{thm:s2} inherits the inputs of \cite{gaussjet}\\
Theorems~\ref{thm:brauer}, \ref{thm:tower}, Propositions~\ref{prop:converse}, \ref{prop:surface} & classical, given the hypothesis on \(B\); the geometric lemmas of \cite{thr}\\
Corollary~\ref{cor:unmarked} & additionally the descent hypothesis on the base, unconditional for abelian \(5\)-extensions as in \cite{thr}\\
\S\ref{sec:stages} & the published inputs and geometric lemmas of \cite[Theorem A]{thr}\\
Theorems~\ref{thm:gadget}, \ref{thm:index}, Corollary~\ref{cor:indextower} & classical; the geometric lemma of \cite{geocuts}\\
Corollary~\ref{cor:hidden} & the hypothesis on \(B\), unconditional for abelian \(K\) as above\\
\S\ref{sec:flat} & classical\\
\bottomrule
\end{longtable}}

Statements imported from the December 2026 preprints are hypotheses. We have checked their wording in the cited sources and have not verified their proofs. This paper is unrefereed and makes no claim of priority. Proofs omitted or compressed here are in the \href{\repourl/tree/main/notes}{accompanying notes}, and \href{\repourl/tree/main/checks}{scripts} contain finite sanity checks. Section~\ref{sec:formal} describes which steps have been checked in Lean and records how this paper was produced.

\section{Ordinary primes in every bounded window}\label{sec:ordinary}

Section 3 of \cite{p2} produces infinitely many ordinary primes and explicitly makes no density claim. Hacon \cite{hacon} obtains positive upper natural density from a density-one trace hypothesis. The note \cite{adv} reaches positive lower logarithmic density on windows of growing logarithmic length, and lists as its third priority the replacement of that window by one of bounded length. The missing input is a lemma already present in ATC XVII \cite{xvii}. An earlier note \cite{wb} used it to obtain integral slopes. Combined with the weight theorem of \cite{p2} it gives the full statement.

\subsection{Conventions and inputs}

We follow \cite{p2} and ATC V--VI \cite{v,vi}. A continuous representation of \(G_F=\Gal(\Qbar/F)\) on a finite-dimensional \(\Qbar_\ell\)-space is \emph{geometric} if it is unramified outside finitely many places and de Rham above \(\ell\). The cyclotomic character \(\chi\) has Hodge--Tate label \(1\) and arithmetic Frobenius \(\Frob_v\) acts on it by \(q_v\). For the cohomology of a variety one applies everything to the dual. All representations below are semisimple unless stated otherwise.

Fix a field isomorphism \(\iota:\Qbar_\ell\to\C\) and regard \(\Qbar\subset\C\). Frobenius roots are read in \(\C\) through \(\iota\), and \(h_\tau(V)\) denotes the increasing list of labels at \(\iota^{-1}\tau\) for \(\tau:F\to\C\). For each rational prime \(p\) fix an isomorphism \(\iota_p:\C\to\Qbar_p\) and write \(v_p\) for the induced valuation on \(\C\), normalized by \(v_p(p)=1\). An embedding \(\tau\) \emph{induces} the place \(v(\tau,p)\) of \(F\) pulled back by \(\iota_p\tau\). For a good place \(v\mid p\) of residue degree \(f_v\), let \(\nu_v(V)\) be the increasing list of \(v_p(\alpha)/f_v\) over the roots \(\alpha\) of \(\Frob_v\) on \(V\). Write \(S_j(x)=x_1+\dots+x_j\) for an increasing list \(x\). Say that \(x\) \emph{lies above} \(y\), written \(x\succeq y\), if \(S_j(x)\ge S_j(y)\) for all \(j\) with equality at the last index.

We use throughout the following background from \atc{V}{175-L238}{ATC V, Theorems 1.1--1.3} and \atc{VI}{181-L379}{ATC VI, Theorems 1.1--1.3}: purity, the two integrality bounds, Frobenius semisimplicity, and companions over one Galois CM coefficient field \(B\) for all tensor constructions on a fixed finite list, compatibly with restriction, induction and labelled Hodge numbers.

\begin{lemma}[Newton above Hodge]\label{lem:nh}
Let \(V/F\) be geometric and \(v\mid p\) a good place, unramified over \(\Q\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(F=\Q\) then \(\nu_p(V)\succeq h(V)\).
\item In general \(\nu_v(V)\succeq \bar h_v(V)\), where \(\bar h_v(V)=f_v^{-1}\sum_\tau h_\tau(V)\) over the \(f_v\) embeddings inducing \(v\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The least label of \(\bigwedge^jV\) is \(S_j(h)\), so \(p^{-S_j(h)}\alpha\) is integral for each of its roots by \atc{V}{208-L220}{ATC V, Theorem 1.3}. Both bounds for the determinant give equality at the end.

(b) Pass to the companion of \(V\) at the position \((p,\iota_p^{-1})\). By \atc{VI}{73699-L73724}{the companion rule} its roots at \(v\) are the \(\iota_p\alpha\) and its labels at \(\iota_p\tau\) are \(h_\tau(V)\). Its Weil--Deligne pair at \(v\) is unramified with zero monodromy, so the companion is crystalline at \(v\). For \(f_v=1\) apply \atc{V}{1132-L1163}{the local bound} to exterior powers and to the determinant and its dual. For general \(f_v\) this is weak admissibility for filtered \(\varphi\)-modules with coefficients \cite{bc}: on the subobject spanned by the \(j\) lowest slopes of crystalline Frobenius, the induced filtration at each of the \(f_v\) embeddings has jumps summing to at least the \(j\) smallest jumps there. Translating signs between crystalline and arithmetic Frobenius gives the claim. This is the comparison used in \cite[\S{}2]{fields}.
\end{proof}

Call \((\tau,p)\) \emph{ordinary} for \(V\) if \(f_{v(\tau,p)}=1\) and \(\nu_{v(\tau,p)}(V)=h_\tau(V)\). For \(\gamma\in\Gal(B/\Q)\) let \(V^\gamma\) be the companion whose roots are the \(\gamma\)-conjugates of those of \(V\). Extending \(\gamma\) to \(\C\), it is the companion at \((\ell,\gamma^{-1}\iota)\), and the companion rule gives \(h_\tau(V^\gamma)=h_{\gamma^{-1}\tau}(V)\). Thus ordinarity of all \(V^\gamma\) at all \(\tau\) is ordinarity at every place above \(p\) and every \(p\)-adic embedding of the coefficient field.

\begin{hypothesis}[Effectivity]\label{hyp:E}
Let \(V\ne0\) be geometric over \(\Q\) and pure of one weight. If at all but finitely many good primes every root of \(\Frob_p\) on \(V\) is an algebraic integer, then every label of \(V\) is nonnegative.
\end{hypothesis}

This is the content of \cite[Theorem 1]{p2}, hence rests on ATC V--VI and on the bounded gamma shifts of \cite{gln}. Recall the two weights of \cite[Definitions 4.1--4.2]{fprs}. If \(V\) has weight \(w\) and extreme labels \(a\le b\), so that \(a+b=w\), its width is \(D=w_{\alg}=b-a=w-2a\). An integer \(r\) passes the coefficient test outside a finite set \(S\) of primes if the coefficients of the centered Euler product, scaled by \(n^{r/2}\) and with the factors at \(S\) deleted, are algebraic integers in one number field. Write \(r_S\) for the least such \(r\); \cite[Theorem 1]{p2} asserts \(r_S=D\). Now if \(a<0\), integrality of the roots makes the unscaled coefficients integral in \(B\), so the exponent \(w\) passes outside a finite set, while \(w<D\). (If \(w<0\) the product of the roots would be a nonzero algebraic integer of absolute value below one.) Equivalently: \emph{if \(V\) has least label \(0\), then for infinitely many good \(p\) some root of \(V\), or of one of its coefficient conjugates, has \(v_p<1\).} Apply the hypothesis to \(V\otimes\chi^{-1}\), whose roots are units away from \(p\).

\begin{hypothesis}[Propagation of denominators]\label{hyp:D}
This is \atc{XVII}{3742-L3761}{ATC XVII, Lemma 9.2}. Let \(c\) be an integral combination of characters of geometric representations of \(G_\Q\) such that, off a finite set, \(t_{p,j}=c(\Frob_p^j)\in\Q\) has logarithmic height \(O(1+j\log p)\) for all \(j\ge1\). There is a further finite exceptional set with the following property. If at one remaining \(p\) we have \(t_{p,j}=\sum_i a_i\beta_i^j\) with distinct nonzero algebraic \(\beta_i\), nonzero integers \(a_i\), and some \(\beta_i\) of negative valuation at a finite place, then there are \(R,\eta>0\) with
\[
\sum_{\substack{|\log q-T|\le R\\ t_{q,1}\notin\Z}}\frac{\log q}{q}\ \ge\ \eta\qquad\text{for all large }T .
\]
\end{hypothesis}

\begin{definition}\label{def:abundant}
A set \(\cS\) of rational primes is \emph{abundant} if there are \(R,c>0\) such that for every large real \(T\) at least \(c\,e^T/T\) members \(p\) of \(\cS\) satisfy \(|\log p-T|\le R\).
\end{definition}

The primes furnished by Hypothesis~\ref{hyp:D} are abundant, since each contributes \(O_R(Te^{-T})\) to the sum. Removing a set of natural density zero preserves abundance. An abundant set has positive lower natural density: with \(T=\log x-R\) the window lies below \(x\) and contains \(\gg x/\log x\) members. Consecutive members of an abundant set have bounded ratio after finitely many exceptions. We do not claim that a natural density exists.

\subsection{The detector and the main theorem}

Let \(V_1,\dots,V_m\) be geometric over number fields \(F_1,\dots,F_m\), with common Galois coefficient field \(B\). The \emph{envelope} is the representation of \(G_\Q\)
\[
U=\bigoplus_{i=1}^m\ \bigoplus_{\gamma\in\Gal(B/\Q)}\Ind_{G_{F_i}}^{G_\Q}V_i^\gamma=\bigoplus_w U_w ,
\]
decomposed by weight. Induction is compatible with companions and conjugation preserves weights, so each \(U_w\) has rational characteristic polynomials at good primes. By \atc{V}{1177-L1207}{ATC V, Proposition 2.5} the labels of \(U\) are the union of all \(h_\tau(V_i^\gamma)\), and at an unramified \(p\) the slopes of \(U\) repeat \(f_v\) times the slopes of each block \((i,\gamma,v)\).

For a pure \(U_w\) with labels \(h\) put, following \cite[Proposition 6]{hacon},
\[
\cD(U_w)=\bigotimes_{j:\ h_j<h_{j+1}}\Bigl(\textstyle\bigwedge^jU_w\otimes\chi^{-S_j(h)}\Bigr),\qquad \cD=\bigotimes_w\cD(U_w),
\]
an empty tensor product being the unit. Then \(\cD\) is pure, has least label \(0\) with multiplicity one, integral roots and rational integral traces \(d_p=\tr\cD(\Frob_p)\). As in \cite{hacon}, \(p\nmid d_p\) if and only if \(\nu_p(U_w)=h(U_w)\) for all \(w\): at a vertex of contact the minimizing wedge is unique, and between two contacts convexity pins the polygon to the chord.

\begin{lemma}[Splitting into blocks]\label{lem:blocks}
If \(\nu_p(U_w)=h(U_w)\) for all \(w\), then for every block \((i,\gamma,v)\) above \(p\) one has \(\nu_v(V_i^\gamma)=h_\tau(V_i^\gamma)\) at each \(\tau\) inducing \(v\).
\end{lemma}
\begin{proof}
For lists of equal length and sum, \(x\succeq y\) implies \(\|x\|^2\le\|y\|^2\) with equality only if \(x=y\). By Lemma~\ref{lem:nh}(b) and convexity, \(f_v\|\nu_v\|^2\le f_v\|\bar h_v\|^2\le\sum_\tau\|h_\tau\|^2\). Summing over blocks gives equality throughout, so that \(\nu_v=\bar h_v\) and, by strict convexity, \(h_\tau=\bar h_v\) for each \(\tau\). This is the argument of \cite[\S{}2]{fields}.
\end{proof}

\begin{theorem}[Abundance of ordinary primes]\label{thm:abundant}
Assume Hypotheses~\ref{hyp:E} and~\ref{hyp:D}. Let \(V_1,\dots,V_m\) be geometric over number fields and let \(L/\Q\) be finite. The following set of rational primes is abundant: good \(p\) splitting completely in \(L\) and in every \(F_i\), such that \((\tau,p)\) is ordinary for \(V_i^\gamma\) for all \(i\), all \(\gamma\in\Gal(B/\Q)\) and all embeddings \(\tau\).
\end{theorem}

\begin{proof}
Replace \(L\) by the Galois closure of the compositum of \(L\), \(B\) and the \(F_i\), and put \(\Gamma=\Gal(L/\Q)\). If \(\cD\) is the unit, every good prime is ordinary for \(U\) and the claim is the Chebotarev theorem in fixed multiplicative windows, followed by Lemma~\ref{lem:blocks}. Otherwise let
\[
c=\tr\bigl(\cD\otimes\chi^{-1}\otimes\Qbar_\ell[\Gamma]\bigr).
\]
Its values on Frobenius powers are rational of height \(O(1+j\log p)\). By Hypothesis~\ref{hyp:E} applied to \(\cD\otimes\chi^{-1}\) there is a prime \(p_0\) outside all exclusions of Hypothesis~\ref{hyp:D} at which some root \(\alpha\) of \(\cD\) has \(v_{p_0}(\alpha)<1\); the polynomial is rational, so the choice of valuation is immaterial. The roots of the regular representation at \(p_0\) are roots of unity and all multiplicities in \(c\) are positive, so \(c\) has a base of negative valuation at \(p_0\). The prime \(p_0\) need not split in \(L\).

Hypothesis~\ref{hyp:D} now gives an abundant set of \(q\) with \(c(\Frob_q)\notin\Z\). At such \(q\) the regular character is nonzero, so \(q\) splits completely in \(L\) and \(c(\Frob_q)=|\Gamma|\,d_q/q\). Hence \(q\nmid d_q\), every \(U_w\) is ordinary at \(q\), and Lemma~\ref{lem:blocks} concludes.
\end{proof}

\begin{corollary}[Varieties]\label{cor:var}
Under the same hypotheses, let \(X_1,\dots,X_m\) be smooth projective over number fields. There is an abundant set of rational primes \(p\), split completely in a prescribed finite extension, at which every \(X_i\) has good ordinary reduction in the sense of Bloch--Kato \cite{bk} at every place above \(p\). The same lower density passes to the applications in \cite[\S\S5--6]{hacon} over number fields, in particular to the weak ordinarity statement of Musta\c{t}\u{a}--Srinivas \cite{ms}.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:abundant} to the semisimplified duals of all \(H^n_{\et}(X_{i,\Qbar},\Q_\ell)\). Outside finitely many primes, equality of Newton and Hodge polygons in all degrees is equivalent to ordinarity, by \cite[Proposition 7.3]{bk} as recalled in \cite[Proposition 6]{hacon}. A positive proportion of rational primes below \(x\) yields a positive proportion of degree-one places of any fixed field in which they split.
\end{proof}

\begin{corollary}[Automorphic forms]\label{cor:aut}
Assume in addition ATC VII--VIII \cite{vii,viii}. Let \(\pi\) be a cuspidal automorphic representation of \(\GL_n(\A_F)\) which becomes \(L\)-algebraic after a twist by a real power of the norm. Then the set of rational primes \(p\), split completely in \(F\), at which \(\pi\) is ordinary at every place above \(p\) and every \(p\)-adic embedding of its coefficient field, is abundant.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:abundant} to the geometric representation attached to the algebraic twist by \atc{VIII}{271-L295}{ATC VIII}. Here ordinarity of \(\pi_v\) means equality of the Newton polygon of its Satake parameters, in the normalization of that twist, with the polygon of its infinitesimal character.
\end{proof}

For classical newforms Wang, Yi and Zhang \cite[Theorem 1.2]{wyz} prove by a different method positive lower density of primes ordinary at \emph{some} coefficient place. Theorem~\ref{thm:abundant} asks for all places simultaneously and for several forms at once, at the price of its two hypotheses.

\subsection{Reading Hodge data off one window}

\begin{corollary}\label{cor:read}
Assume Hypotheses~\ref{hyp:E} and~\ref{hyp:D}. Let \(V/F\) be geometric and \(Z\) any set of primes of natural density zero. There is \(R>0\) such that for every large \(T\), every \(\tau:F\to\C\) and every \(j\),
\[
S_j\bigl(h_\tau(V)\bigr)=\min\Bigl\{S_j\bigl(\nu_{v(\tau,p)}(V)\bigr):\ |\log p-T|\le R,\ p\notin Z,\ p\text{ good and split in }F\Bigr\}.
\]
If \(F=\Q\) and \(V\) is pure of width \(D=w_{\alg}\), the least exponent \(r\) passing the coefficient test on the Euler factors in any one such window equals \(D\). In particular the arithmetic coniveau \(f\) of \cite[\S{}4]{p2}, the largest \(j\) for which \(p^{-j}\alpha\) is integral for all roots \(\alpha\) at almost all \(p\), is attained in every window, separately at each embedding and for each irreducible constituent after any finite restriction.
\end{corollary}
\begin{proof}
The inequality \(\le\) is Lemma~\ref{lem:nh} and equality holds at the primes of Theorem~\ref{thm:abundant}. For the weight, an ordinary prime in the window has a root of valuation \(a=\min h\), so no \(r<D\) works; \(r=D\) works globally.
\end{proof}

The last clause is genuinely stronger than Hypothesis~\ref{hyp:E}, which controls only the least label over all embeddings simultaneously. Over a CM field a constituent may have least label \(0\) at one embedding and \(3\) at another; the corollary recovers both.

One can also insist that the individual coefficients \(e_j\) of the characteristic polynomial, rather than the partial sums of slopes, attain these minima. This removes cancellation inside flat parts of the polygon, as in \cite[\S{}3]{fields}.

\begin{proposition}[No cancellation]\label{prop:nocancel}
In Theorem~\ref{thm:abundant} one may require in addition that for all \(i,\gamma,\tau\) and \(1\le j\le\dim V_i\),
\[
v_p\bigl(e_j(\Frob_{v(\tau,p)}\mid V_i^\gamma)\bigr)=S_j\bigl(h_\tau(V_i^\gamma)\bigr).
\]
Consequently, for \(V/\Q\) pure of width \(D\ge2\), the primes at which the rescaled first coefficient \(p^{(D-2)/2}c_p\) fails to be an algebraic integer form an abundant set.
\end{proposition}
\begin{proof}
Let \(K\) be a Galois extension of \(\Q\) containing \(L\), \(B\) and the \(F_i\) over which the joint monodromy \(H\) of all \(G_\Q\)-transports of all \(V_i^\gamma|_K\) is connected. Let \(\cW\) be this transport-stable list and \(f=\prod_{W\in\cW}\prod_{j\ge1}\tr(\bigwedge^jW)\) on \(H\). The integer \(A=\sum_{W,j}S_j(h_\tau(W))\) does not depend on \(\tau\), by transport stability. Induce \(f\) to \(G_\Q\) and put \(c=\chi^{-A-1}f^{\mathrm{ind}}\). Products over \(\gamma\) are field norms, so the values are rational.

Discard split primes at which distinct torus monomials of \(f\) take equal values; this costs density zero by \atc{XVII}{2638-L2647}{ATC XVII, Lemma 5.3}, exactly as in \atc{XVII}{3829-L3853}{the proof of Proposition 9.3} there. At a remaining split \(p\) the least monomial valuation of \(f\) is \(b_p=\sum_{W,j}S_j(\nu(W))\ge A\). Theorem~\ref{thm:abundant} applied to the \(V_i\) with prescribed field \(K\) supplies such a \(p\) outside the exclusions with \(b_p=A\). Hypothesis~\ref{hyp:D} for \(c\) then supplies abundantly many split \(q\) with \(A\le b_q\le v_q(f)\le A\). Equality for the product forces equality in each factor. For the final sentence, \(v_p(e_1)=a\) gives \(v_p(p^{-a-1}e_1)=-1\).
\end{proof}

\section{Ordinarity for a whole tensor category}\label{sec:group}

The simultaneous clause of \cite[\S{}3]{p2} handles a finite list. At the primes just constructed the conclusion in fact holds for infinitely many representations at once, namely every tensor construction on the given ones.

\subsection{Closure under tensor operations}

\begin{lemma}\label{lem:closure}
Fix \((\tau,p)\) with \(v(\tau,p)\) of degree one. The class of geometric \(W/K\) for which \((\tau,p)\) is ordinary is closed under duals, direct sums, tensor products and passage to direct summands.
\end{lemma}
\begin{proof}
Duals negate, sums concatenate and tensor products add the two lists entrywise in all pairs. For a summand \(W_1\) of \(W=W_1\oplus W_2\), the defect \(\|h_\tau(W)\|^2-\|\nu_v(W)\|^2\) is nonnegative, vanishes exactly in the ordinary case, and is additive.
\end{proof}

Let \(V/F\) be geometric and \(K/F\) finite Galois over \(\Q\) such that the Zariski closure \(G\) of the image of \(G_K\) on \(V\oplus\chi\) is connected. Every algebraic representation \(W\) of \(G\) is a summand of a sum of tensor products of \(V\oplus\chi\) and its dual \atc{XVII}{603-L652}{(ATC XVII, Lemma 2.1)}, hence geometric over \(K\) and unramified wherever \(V\) is.

\begin{theorem}[Tannakian ordinarity]\label{thm:tannaka}
Assume Hypotheses~\ref{hyp:E} and~\ref{hyp:D}. There is an abundant set of primes \(p\) split completely in \(K\) such that, for every embedding \(\tau\) of \(K\) and \emph{every} algebraic representation \(W\) of \(G\), the pair \((\tau,p)\) is ordinary for \(W\).
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:abundant} to \(V|_K\) with \(L=K\) and use Lemma~\ref{lem:closure}.
\end{proof}

For an abelian variety \(A/K\) with all endomorphisms defined over \(K\), a single abundant set thus serves every summand of the cohomology of every power \(A^n\), with no loss as \(n\) grows. The same set works for all Schur functors of a given \(V\).

\subsection{The Newton cocharacter}

To say more we record slopes inside \(G\). Let \(T\subset G\) be a maximal torus, fix positive roots, and write \(X_*(T)^+_\Q\) for dominant rational cocharacters and \(W_\lambda\) for the irreducible module of highest weight \(\lambda\). For \(x\in X_*(T)_\Q\) and a module \(W\), let \([x]_W\) be the increasing list of \(\pair{\xi}{x}\) over the weights \(\xi\) of \(W\). By \atc{XVII}{832-L858}{ATC XVII, Proposition 2.6} there is a unique dominant \(\mu_\tau\in X_*(T)\) with \([\mu_\tau]_W=h_\tau(W)\) for all \(W\).

\begin{lemma}\label{lem:nu}
For each good place \(v\mid p\) of \(K\) there is a unique \(\nu_v\in X_*(T)^+_\Q\) such that \([\nu_v]_W=\nu_v(W)\) for every algebraic \(G\)-module \(W\). It is characterized by
\[
\pair{\lambda}{\nu_v}=\max\{\text{normalized slopes of }W_\lambda\text{ at }v\}.
\]
\end{lemma}
\begin{proof}
Choose a form of \((G,T)\) over \(\Qbar\). The element \(g=\Frob_v\in G(\Qbar_\ell)\) is semisimple. Invariant regular functions on \(G\) are spanned by irreducible characters, whose values at \(g\) are algebraic. So the image of \(g\) in the adjoint quotient \(G/\!/G\cong T/\mathrm{Weyl}\) is a \(\Qbar\)-point and lifts to some \(y\in T(\Qbar)\). Then \(y\) and \(g\) have the same characteristic polynomial on every \(W\). Put \(\pair{\xi}{\nu_v}=v_p(\xi(y))/f_v\) and move to the dominant chamber. Uniqueness follows from the displayed formula, since dominant weights span \(X^*(T)_\Q\).
\end{proof}

For dominant \(x,x'\) write \(x\le_\Q x'\) if \(\pair{\lambda}{x}\le\pair{\lambda}{x'}\) for all dominant \(\lambda\), with equality when \(\lambda\) is a character of \(G\); equivalently \(x'-x\) is a nonnegative rational combination of simple coroots, or \(x\) lies in the convex hull of the Weyl orbit of \(x'\) \cite[\S{}2]{rr}. Write \(x\le x'\) if moreover \(x'-x\) lies in the coroot lattice.

\begin{lemma}\label{lem:dom}
If \(f_v=1\) and \(v=v(\tau,p)\), then \(\nu_v\le_\Q\mu_\tau\). For general \(v\), \(\nu_v\le_\Q\bar\mu_v:=f_v^{-1}\sum_\tau\mu_\tau\), the sum of dominant representatives over the embeddings inducing \(v\).
\end{lemma}
\begin{proof}
Compare largest entries in Lemma~\ref{lem:nh}(b) for \(W_\lambda\); the largest entry of \([x]_{W_\lambda}\) is \(\pair{\lambda}{x}\) for dominant \(x\). Characters of \(G\) give equality.
\end{proof}

\begin{proposition}\label{prop:gord}
Let \(f_v=1\), \(v=v(\tau,p)\). The following are equivalent: \(\nu_v=\mu_\tau\); \((\tau,p)\) is ordinary for \(V\); \((\tau,p)\) is ordinary for some module \(W\) on which \(G^\der\) acts with finite kernel.
\end{proposition}
\begin{proof}
The quadratic form \(Q_W(x)=\sum_{\xi\in W}\pair{\xi}{x}^2\) is Weyl invariant. If \(\nu_v\in\operatorname{conv}(\mathrm{Weyl}\cdot\mu_\tau)\) and \(Q_W(\nu_v)=Q_W(\mu_\tau)\), write \(\nu_v\) as a convex combination of the orbit. Since \(\nu_v-\mu_\tau\) lies in the span of the coroots, on which \(Q_W\) is positive definite under the finiteness assumption, strict convexity forces \(\nu_v\) to be a vertex, hence \(\nu_v=\mu_\tau\).
\end{proof}

We call such \((\tau,p)\) \emph{\(G\)-ordinary}. In this language Theorem~\ref{thm:tannaka} says \(\nu_{v(\tau,p)}=\mu_\tau\) for all \(\tau\) on an abundant set.

\begin{corollary}[The Hodge cocharacter is a maximum]\label{cor:max}
Assume Hypotheses~\ref{hyp:E} and~\ref{hyp:D}. For each \(\tau\), the cocharacter \(\mu_\tau\) is the greatest element, for \(\le_\Q\), of the finite set of cocharacters \(\nu_{v(\tau,p)}\) as \(p\) runs over good primes split in \(K\) in any sufficiently late window of fixed logarithmic width. Thus the pair \((G,\{\mu_\tau\})\) is determined by the Frobenius classes in \(G\).
\end{corollary}
\begin{proof}
Finiteness: the \(\nu_v\) are bounded by Lemma~\ref{lem:dom} and have bounded denominators, because on a faithful module of dimension \(d\) with coefficients in \(B\) all slopes lie in \(\frac1{N}\Z\) for some fixed \(N\). The rest is Lemma~\ref{lem:dom} and Theorem~\ref{thm:tannaka}.
\end{proof}

\begin{remark}
Knowing ``the Frobenius class in \(G\)'' means knowing the characteristic polynomials on all \(W_\lambda\), or on a generating set of the representation ring. For \(G=\GL_n\) this is Corollary~\ref{cor:read}. When several non-conjugate cocharacters induce the same list on \(V\), for instance in the presence of outer automorphisms, Corollary~\ref{cor:max} separates them through other modules.
\end{remark}

\begin{remark}[Local structure]
At a \(G\)-ordinary \((\tau,p)\) the crystalline companion of any \(W\) over \(K_v=\Q_p\) is ordinary in the sense of Greenberg and Perrin-Riou: it stabilizes a full flag of subspaces whose graded pieces realize the individual labels, each rank-one piece being crystalline. This is the standard consequence of equality of the polygons \cite{pr}. We do not use it below.
\end{remark}

\section{What survives without effectivity}\label{sec:free}

Hypothesis~\ref{hyp:E} imports the bounded gamma shifts \cite{gln} from outside the ATC series. This section drops it and keeps only ATC V--VI, the monodromy formalism and geometric lifts of ATC XVII, and Hypothesis~\ref{hyp:D}.

\subsection{Exposed polygons}

Let \(V/\Q\) be geometric with rational characteristic polynomials at good primes; for instance any \(U_w\) above, or the dual cohomology of a variety. Let \(d=\dim V\) and let \(\cN(V)\) be the finite set of lists \(\nu\) with \(\nu_p(V)=\nu\) for infinitely many \(p\). For a nonincreasing real vector \(\beta\) put \(\beta\cdot\nu=\sum_i\beta_i\nu_i\). Call \(\nu_*\in\cN(V)\) \emph{exposed} if it is the unique minimizer on \(\cN(V)\) of \(\beta\cdot\nu\) for some strictly decreasing \(\beta\).

\begin{proposition}\label{prop:exposed}
Assume Hypothesis~\ref{hyp:D} and fix a finite Galois \(L/\Q\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every nonincreasing \(\beta\in\Z^d\), \(m(\beta)=\min_{\cN(V)}\beta\cdot\nu\) is an integer, and the primes split in \(L\) with \(\beta\cdot\nu_p(V)=m(\beta)\) are abundant.
\item Every exposed \(\nu_*\) has integer entries and occurs on an abundant set of primes split in \(L\). At least one exposed list exists.
\end{enumerate}
\end{proposition}
\begin{proof}
Let \(\mathbb S_\beta V\) be the irreducible representation of \(\GL(V)\) of highest weight \(\beta\). Its weights lie in the convex hull of the permutations of \(\beta\), so the least slope of \(\mathbb S_\beta V\) at \(p\) is \(\beta\cdot\nu_p(V)\). Its traces are rational and, at good \(q\), integral away from \(q\). Consider \(c_u=\tr(\mathbb S_\beta V\otimes\chi^{-u}\otimes\Qbar_\ell[\Gal(L/\Q)])\) for the finitely many integers \(u\) in a range containing all \(\beta\cdot\nu_p\pm1\), and discard their exclusions together with all primes whose list is not in \(\cN(V)\). Put \(u=\lfloor m(\beta)\rfloor+1\) and take a witness attaining \(m(\beta)\). At the abundant split primes furnished by \(c_u\), the rational number \(\tr\mathbb S_\beta V(\Frob_q)\) has valuation in \([m(\beta),u)\), hence equal to \(u-1\). So \(m(\beta)=u-1\) and these primes attain it.

For (b) perturb \(\beta\) to a rational vector and clear denominators to get an integral strictly decreasing \(\beta\) with the same unique minimizer. For large \(k\) both \(k\beta\) and \(k\beta+e_i\) are nonincreasing with that minimizer, so \(\nu_{*,i}=m(k\beta+e_i)-m(k\beta)\in\Z\). A generic strictly decreasing \(\beta\) has a unique minimizer. This transposes \cite[\S{}3]{fields} from upper to lower density.
\end{proof}

\subsection{Integral Newton cocharacters}

Return to \(V/F\), \(K\) and connected \(G\) as in Section~\ref{sec:group}. Let \(\prod_JJ\) be the simply connected cover of \(G^\der\), and for \(x\in X_*(T)_\Q\) let \(x_J\) be its projection to the adjoint torus of \(J\), viewed as a rational cocharacter of \(J\). Write \(P_J\supset Q_J\) for the weight and root lattices and \(P_J^\vee\supset Q_J^\vee\) for the coweight and coroot lattices.

We use the following form of \cite[\S{}2]{wb}, which is \atc{XVII}{3773-L3915}{ATC XVII, Proposition 9.3} without discriminants.

\begin{lemma}[Integral slopes]\label{lem:intslopes}
Assume Hypothesis~\ref{hyp:D}. Given finitely many geometric representations over number fields and a finite extension of \(\Q\), there are a larger \(K\), Galois over \(\Q\), and an abundant set of primes split completely in \(K\) at which, for every \(\tau\) and every listed representation \(W\), all slopes \(\nu_{v(\tau,p)}(W)\) are integers and \(v_p(e_j(\Frob\mid W))=S_j(\nu(W))\) for all \(j\).
\end{lemma}
\begin{proof}[Sketch]
Twist each irreducible constituent into nonnegative labels, adjoin all coefficient conjugates and \(G_\Q\)-transports, and pass to \(K\supseteq B\) with connected joint monodromy. Form \(f\) and \(f^{\mathrm{ind}}\) as in Proposition~\ref{prop:nocancel} and discard collisions. Let \(b_p\ge0\) be the least monomial valuation. After removing the exclusions for \(\chi^{-u}f^{\mathrm{ind}}\) in the bounded range of possible \(u\), put \(u=1+\min_p\lfloor b_p\rfloor\). Hypothesis~\ref{hyp:D} yields abundant \(q\) with \(u-1\le b_q\le v_q(f)\le u-1\), so each exterior trace attains its least monomial valuation. These valuations are integers because \(q\) splits in \(B\).
\end{proof}

\begin{theorem}[Integrality in the Kottwitz order]\label{thm:kottwitz}
Assume Hypothesis~\ref{hyp:D}. After enlarging \(K\) there is an abundant set of primes \(p\) split completely in \(K\) such that for every embedding \(\tau\) of \(K\),
\[
\mu_\tau-\nu_{v(\tau,p)}\in\textstyle\sum_{\alpha\ \mathrm{simple}}\Z_{\ge0}\,\alpha^\vee .
\]
In particular \(\nu_{v(\tau,p)}\in X_*(T)\) and \(\nu_{v(\tau,p)}\le\mu_\tau\).
\end{theorem}

\begin{proof}
Enlarge \(K\) to contain \(\sqrt{-1}\). For each simple factor \(J\) choose finitely many nontrivial irreducible \(J\)-modules \(R\) whose weights together generate \(P_J/Q_J\); one minuscule module suffices except in type \(D_{2m}\), where the two half-spin modules do, and any nontrivial module suffices when \(P_J=Q_J\). By \atc{XVII}{1118-L1130}{ATC XVII, Proposition 3.4} each projective action \(G_K\to\mathrm{PGL}(R)\) has a geometric lift \(Y_R\). Apply Lemma~\ref{lem:intslopes} to \(V\), \(\chi\) and all \(Y_R\), obtaining a larger \(K\) and an abundant set. Let \(G'\) be the connected joint monodromy of \(V\oplus\chi\) and the \(Y_R\) over this \(K\). The kernel of \(G'\to G\) acts on each \(Y_R\) through scalars, so \(G'^{\der}\to G^\der\) is an isogeny and the projections of Newton and Hodge cocharacters of \(G'\) to each \(J\) are those of \(G\).

Fix \(p\) in the set, \(\tau\), and write \(\nu,\mu\) for the two dominant cocharacters of \(G'\) and \(\delta=\mu-\nu\). On \(Y_R\) the factor \(J\) acts through \(R\), the other factors trivially and the center by one character. Hence for \(x\in\{\nu,\mu\}\) the list \([x]_{Y_R}\) is \(\{\pair{\xi}{x_J}+c_x\}_{\xi\in R}\). The weights of \(R\) sum to zero and the two lists have equal sums, so \(c_\nu=c_\mu\). Both lists are integral, whence \(\pair{\xi}{\delta_J}\in\Z\) for all weights \(\xi\) of \(R\). Differences of entries of \([\nu]_{Y_R}\) include \(\pair{\alpha}{\nu_J}\) for every root \(\alpha\) of \(J\), because \(\Lie J\subset\End R\); so \(\delta_J\) is integral on \(Q_J\). Ranging over the chosen \(R\), \(\delta_J\) is integral on \(P_J\), that is \(\delta_J\in Q_J^\vee\).

By Lemma~\ref{lem:dom}, \(\delta\) is a nonnegative rational combination of simple coroots of \(G\). Its components \(\delta_J\) determine it, and a nonnegative rational combination lying in the coroot lattice has nonnegative integral coefficients.
\end{proof}

Call a dominant \(\mu_J\in P_J^\vee\) \emph{minuscule or zero} if \(\pair{\alpha}{\mu_J}\in\{-1,0,1\}\) for every root \(\alpha\).

\begin{corollary}[Minuscule monodromy]\label{cor:minuscule}
Assume Hypothesis~\ref{hyp:D}. Suppose that for every simple factor \(J\), every embedding and every conjugate of the Hodge cocharacter under the full monodromy group of \(V\), the projection \(\mu_{\tau,J}\) is minuscule or zero. Then the conclusion of Theorem~\ref{thm:tannaka} holds over a suitable \(K\). In particular, if \(V/\Q\) is pure, \(r_S=w_{\alg}\) for every finite \(S\).
\end{corollary}
\begin{proof}
The hypothesis is insensitive to enlarging \(K\) \atc{XVII}{843-L857}{(ATC XVII, Proposition 2.6)}. By Theorem~\ref{thm:kottwitz}, \(\nu_J\le\mu_J\) in \(P_J^\vee\). Minuscule coweights and zero are exactly the minimal elements of the dominance order on dominant coweights \cite[Proposition 1.12]{stembridge}, so \(\nu_J=\mu_J\) for all \(J\) and \(\nu=\mu\). For the weight: at such a split prime \(V\) has a root of valuation \(\min h(V)\), and the upper bound \(r_S\le w_{\alg}\) is integrality.
\end{proof}

More generally, with no hypothesis on \(V\), let \(G^\flat\) be the quotient of \(G\) by the images of those \(J\) having some non-minuscule projection. At the primes of Theorem~\ref{thm:kottwitz} every algebraic representation of \(G^\flat\) is ordinary.

\begin{remark}[Comparison and boundary]
The range of \cite[\S{}5]{wb} consists of groups in which each factor has one nontrivial module of spread at most one for \emph{all} its cocharacters simultaneously, and the proof passes through abelian varieties. Corollary~\ref{cor:minuscule} tests cocharacters one at a time and constructs no abelian variety. It therefore also covers minuscule cocharacters of \(E_6\) and \(E_7\), three different nodes on one \(D_4\), and several interior nodes on one factor of type \(A\), all excluded in \atc{XVII}{2184-L2210}{ATC XVII, Proposition 4.3}. In these cases integrality of the slopes of a single module is not enough: for the \(27\)-dimensional module of \(E_6\) a minuscule cocharacter has exponents \(0^{10},1^{16},2^{1}\), and the integral list \(0^9,1^{18}\) lies strictly above it. The lattice condition \(\delta_J\in Q_J^\vee\) is what excludes such lists.

The same proposition of \cite{stembridge} shows that every non-minuscule dominant coweight strictly dominates another. So Theorem~\ref{thm:kottwitz} alone cannot decide any further case. For labels \(0,k-1\) with \(k\ge4\) on \(\GL_2\), the lists \(1,k-2\) remain invisible to this argument. When some detector has width at most two, the classical bounded-trace argument of Serre and Katz supplies witnesses \cite{sawin}, \cite[\S{}5]{density}; Hypothesis~\ref{hyp:D} then upgrades them, but in that range the exact density is already known.
\end{remark}

\subsection{Outside the identity component}\label{sec:outside}

Let now \(V/\Q\) have possibly disconnected monodromy \(\widetilde G\), and let \(K/\Q\) be the Galois field cut out by \(\widetilde G/G\), \(G=\widetilde G^\circ\). For \(\sigma\in\Gal(K/\Q)\) of order \(f\) and a prime \(p\) whose Frobenius at a chosen prolongation acts on \(K\) as \(\sigma\), the induced place \(v\) of \(K\) has residue degree \(f\) and \(\nu_v\le_\Q\bar\mu_v\) by Lemma~\ref{lem:dom}. Equality \(\nu_v=\bar\mu_v\) is the group-theoretic form of \(\mu\)-ordinarity; compare \cite{clmpt} for abelian varieties.

\begin{proposition}[A blind spot]\label{prop:blind}
Let \(R\) be any algebraic representation of \(\widetilde G\), pure or not, possibly tensored with an Artin representation. At every good \(p\) in the class of \(\sigma\), the least slope of \(R\) is at least \(\min_\xi\pair{\xi}{\bar\mu_v}\ge\min h(R)\), the minimum running over weights of \(R|_G\).
\end{proposition}
\begin{proof}
The normalized slopes of \(\Frob_p\) on \(R\) are those of \(\Frob_v=\Frob_p^f\), and Artin factors contribute slope zero. Apply Lemma~\ref{lem:dom} to each constituent of \(R|_G\). Each \(\mu_\tau\) restricts to a Hodge cocharacter of \(R\), so \(\min_\xi\pair{\xi}{\mu_\tau}=\min h(R)\) for every \(\tau\), and averaging cannot decrease the minimum.
\end{proof}

Thus no witness criterion of the kind provided by Hypothesis~\ref{hyp:E}, applied to any tensor construction on \(V\), can be guaranteed to land in a non-identity class. When the second inequality is strict for the detector in use, witnesses in that class are impossible. The central part of \(\nu_v\) is nevertheless always correct, since characters of \(G\) satisfy equality in Lemma~\ref{lem:dom}; for potentially abelian \(V\) every good prime is \(\mu\)-ordinary.

What does transfer is propagation. Let \(\cC\subset\Gal(K/\Q)\) be a union of divisions, that is, stable under conjugation and under \(\sigma\mapsto\sigma^k\) for \(\gcd(k,|\sigma|)=1\). All elements of one division generate conjugate subgroups and so define the same \(\bar\mu\) up to conjugacy.

\begin{proposition}[Propagation within a class]\label{prop:class}
Assume Hypothesis~\ref{hyp:D}. Let \(V/\Q\) be pure with rational good polynomials and at least one interior Hodge vertex, and let \(\cC\) be as above for any finite Galois quotient of \(G_\Q\). If \(\nu_p(V)=h(V)\) for infinitely many \(p\) with Frobenius in \(\cC\), then the set of such \(p\) is abundant.
\end{proposition}
\begin{proof}
By Artin's induction theorem a positive multiple \(M\cdot 1_\cC\) is an integral combination of characters of permutation representations of the finite quotient \(\Gamma\). Put \(c=M\,1_\cC\cdot\tr(\cD(V)\otimes\chi^{-1})\). Choose a witness \(p\) in \(\cC\) outside the exclusions, with Frobenius image \(\sigma\) of order \(f\) and unique unit root \(u\) of \(\cD(V)\). Then \(t_{p,j}=M\,1_{(\,\gcd(j,f)=1)}\sum_\alpha(\alpha/p)^j\). Expanding the periodic factor in characters \(j\mapsto\zeta^j\), \(\zeta\in\mu_f\), the bases \(u\zeta/p\) have total coefficient function \(j\mapsto M\,1_{(\gcd(j,f)=1)}\), which is not identically zero, and no other root contributes to these bases because \(u\) is the only root of valuation zero. So some base of valuation \(-1\) survives. At the resulting primes \(q\), necessarily in \(\cC\), one has \(q\nmid d_q\).
\end{proof}

The proof used only that the witness has a single root of least valuation. It therefore applies verbatim to any detector \(R/\Q\) with rational traces and least label \(0\), for instance a single factor \(\bigwedge^jV\otimes\chi^{-S_j(h)}\), and shows that contact at one prescribed Hodge vertex also propagates within \(\cC\).

Strict equality in a class with \(f>1\) forces, for each \(G\)-constituent, considerable compatibility among the \(\mu_\tau\) in the orbit. For the genuinely averaged condition \(\nu_v=\bar\mu_v\notin X_*(T)\) an analogous propagation statement requires test functions on the coset \(\sigma G\) whose lowest monomials do not cancel against each other; on a coset where the relevant trace vanishes identically, as for a CM elliptic curve at inert primes, Hypothesis~\ref{hyp:D} has no purchase. We have not pursued a general formulation.

\section{From arithmetic to algebraic type}\label{sec:converse}

The weight comparison of \cite[\S{}2]{p2} applies to cuspidal representations already known to be of algebraic type, and leaves open the deduction of algebraic type from arithmetic data alone \cite[Conjecture 4.10]{fprs}, \cite[Conjectures 3.1.5--3.1.6]{bg}. We settle the part of this problem in which the freedom at infinity is carried by Hecke characters, including characters hidden inside nonabelian constituents. Proofs in full are in the accompanying note \repo{notes/converse.md}.

\subsection{Setting}

Let \(\pi\) be a unitary cuspidal automorphic representation of \(\GL_n(\A_F)\) with Satake classes \(A_v\), whose parameter at each \(\tau:F\to\C\) restricts on \(\C^\times\) to \(\bigoplus_i(z/|z|)^{m_i(\tau)}|z|^{2it_i(\tau)}\). Call the \(t_i(\tau)\) \emph{frequencies} and the \(m_i(\tau)\) \emph{angular weights}. Following Patrikis \cite{patrikis}, \(\pi\) is \emph{W-algebraic} if all frequencies vanish. It is \emph{of algebraic type of parity \(\eps\)} if moreover \(m_i(\tau)\equiv\eps\bmod2\) for all \(i,\tau\); over \(\Q\) this is \cite[Definition 4.1]{fprs}.

On a set of unramified places whose complement among degree-one places has density zero, consider the conditions
\begin{itemize}[leftmargin=2.6em]
\item[{(R)}] all eigenvalues of \(A_v\) are algebraic;
\item[{(T)}] \(\tr A_v\) is algebraic;
\item[{(T\(_r\))}] \(q_v^{r/2}\tr A_v\in E\) for a fixed integer \(r\) and a fixed number field \(E\).
\end{itemize}
Neither integrality nor any bound on conjugates is assumed. If the characteristic polynomials of the \(q_v^{r/2}A_v\) lie in \(E[X]\), as in \cite[Definitions 4.2, 4.7]{fprs}, all three hold.

\begin{hypothesis}[Langlands group]\label{hyp:L}
Temperedness \atc{VII}{204-L208}{ATC VII, Theorem 1.2}, the correspondence between cuspidal representations and irreducible unitary parameters \(P_\pi\) of \(Z_F=\R\times K_F\) with its functoriality \atc{VIII}{206-L332}{ATC VIII, Theorems 1.1--1.3}, and the structure \(K_F/K^\circ=\Gal(\Qbar/F)\), \(K_F/D=W_F^1\) for \(D=\overline{[K^\circ,K^\circ]}\) \atc{X}{424-L432}{ATC X, Lemma 2.1}, together with equidistribution \atc{X}{1618-L1623}{ATC X, Lemma 4.2}.
\end{hypothesis}
\begin{hypothesis}[Geometric correspondence]\label{hyp:G}
For irreducible \(L\)-algebraic parameters of weight zero: the multiset of angular weights at \(\tau\) depends only on the restriction of \(\tau\) to the largest CM or totally real subfield \atc{VIII}{5814-L5850}{ATC VIII, Theorem 18.1(ii)}, and finitely many such parameters have their characteristic polynomials over one number field \atc{VIII}{6123-L6155}{ATC VIII, Corollary 18.4}.
\end{hypothesis}
\begin{hypothesis}[Schanuel]\label{hyp:S}
For \(z\in\C^N\), the transcendence degree of \(\Q(z,e^z)\) is at least the rational rank of \(z\) \cite[Theorem 1.1]{schanuel}.
\end{hypothesis}

\subsection{Hecke characters}

Let \(L\subset\C\) be Galois over \(\Q\) containing \(\sqrt{-1}\), with \(g\) infinite places. For a unitary Hecke character \(\chi\) of \(L\) with components \((z/|z|)^{m_\tau}|z|^{2it_\tau}\) write \(t(\chi)\in\R^g\). For primes \(v_j\) of degree one over distinct rational primes choose \(a_j\equiv1\) modulo a fixed conductor with \((a_j)=v_j^h\), and put \(\lambda_{j,w}=2\log|\tau_w(a_j)|\). These logarithms are jointly independent over \(\Q\), and
\[
\chi(v_j)\in\Qbar^\times\,\xi_j(t(\chi)),\qquad \xi_j(t)=\exp\Bigl(-\frac ih\sum_wt_w\lambda_{j,w}\Bigr).
\]

\begin{lemma}\label{lem:transc}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(\chi(v)\) is algebraic at \(g^2+g+1\) such primes then \(t(\chi)=0\).
\item Assume Hypothesis~\ref{hyp:S}. If \(t_1,\dots,t_s\in\R^g\) span a \(\Q\)-space of dimension \(k\ge1\), then at no more than \(gk\) such primes does \((\xi_j(t_b))_b\) satisfy a relation \(\Phi_j=0\), \(\Phi_j\) a Laurent polynomial over \(\Qbar\), that remains nontrivial as a function of \(\lambda\in\R^g\). For \(k=1\), \(g^2+g+1\) such primes are impossible without Hypothesis~\ref{hyp:S}.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is Waldschmidt's theorem \cite[Corollaire 1.2(b)]{wald}. (b) Let \(u_1,\dots,u_k\) be a basis of \(\sum_b\Z t_b\), \(z_{jl}=-\frac ih\sum_wu_{l,w}\lambda_{j,w}\), \(Y_{jl}=e^{z_{jl}}\). Each \(Y_j\) lies on a hypersurface over \(\Qbar\). If \(k=1\) it is algebraic and the same theorem of Waldschmidt applies to \(u_1\). In general take \(N\) such primes and let \(U\) be the field generated over \(\Q\) by the \(gk\) coordinates \(u_{l,w}\). The \(z_{jl}\) need not be rationally independent at all primes together, since their coefficients are real. Choose a largest set \(\Sigma\) of these primes whose logarithms \(\lambda_{j,w}\) are jointly algebraically independent over \(U\). The \(z_{jl}\) with \(j\in\Sigma\) are then rationally independent, and being imaginary they have joint rank \(gN+k|\Sigma|\) with all the \(\lambda_{j,w}\). The field they generate with their exponentials lies in the field generated over \(\Qbar U\) by all \(\lambda_{j,w}\) and by the \(Y_j\) with \(j\in\Sigma\). Over \(U\) and the logarithms at \(\Sigma\), each prime outside \(\Sigma\) adds at most \(g-1\) to the transcendence degree, by maximality, and each \(Y_j\) with \(j\in\Sigma\) adds at most \(k-1\). Hence \(gN+k|\Sigma|\le gk+gN-(N-|\Sigma|)+(k-1)N\), that is \(N\le gk\).
\end{proof}

\begin{lemma}\label{lem:sq}
Let \(\eta_1,\dots,\eta_s\) be unitary Hecke characters of \(L\) with vanishing frequencies, \(y_b(v)=q_v^{r/2}\eta_b(v)\) and \(\kappa_b=(r+m_\tau(\eta_b)\bmod2)_\tau\). Given a number field \(E_0\) there is a number field \(M\supseteq E_0L\) such that for almost all degree-one \(v\): the \(y_b(v)^2\) lie in \(M\); \(y_b(v)\) and \(y_{b'}(v)\) have the same class modulo \(M^\times\) exactly when \(\kappa_b=\kappa_{b'}\), the trivial class corresponding to \(\kappa=0\); and consequently \(\sum_b\gamma_by_b(v)\in M\) with \(\gamma_b\in M\) forces each partial sum over a class \(\kappa\ne0\) to vanish.
\end{lemma}
\begin{proof}
For \(a\equiv1\) modulo the conductor, \(\bigl(N(a)^{r/2}\eta_b((a))\bigr)^2=\prod_\tau\tau(a)^{r-m_\tau(\eta_b)}\), whose valuation at \(\tau v\) is \(r-m_\tau\). Other ray classes contribute finitely many fixed algebraic factors, which are put into \(M\). Square roots in distinct classes are independent over \(M\).
\end{proof}

\subsection{Potentially abelian parameters}

\begin{theorem}\label{thm:convA}
Let \(\rho:W_F\to\mathrm U(n)\) be an irreducible continuous representation of the global Weil group and \(A_v=\rho(\Frob_v)\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item (R) implies that \(\rho\) is W-algebraic.
\item (T) implies the same under Hypothesis~\ref{hyp:S}, and unconditionally if \(n\le2\) or if the frequency vectors of the characters into which \(\rho\) splits have rational rank at most one.
\item If \(\rho\) is W-algebraic, (T\(_r\)) implies that \(\rho\) is of algebraic type of parity \(r\bmod2\).
\end{enumerate}
\end{theorem}
\begin{proof}
Over some \(L\) as above, \(\rho|_{W_L}=\bigoplus_b\chi_b\) with characters having a common restriction to the central \(\R\). Any nonempty subsum of the \(\chi_b\) is nonzero on a set of primes of positive density, by orthogonality of characters. (a) is Lemma~\ref{lem:transc}(a). For (b), group the characters by frequency vector; at primes where one group with nonzero frequency has nonzero sum, the algebraicity of \(\sum_b\chi_b(v)\) is a nontrivial relation. If \(n=2\) and \(s=\chi_1(v)+\chi_2(v)\ne0\) is algebraic, then \(\chi_1\chi_2(v)=s/\bar s\) because \(|\chi_b|=1\), so both values are algebraic. For (c) apply Lemma~\ref{lem:sq}.
\end{proof}

This applies to every cuspidal \(\pi\) matching \(\rho\), in particular to automorphic inductions of Hecke characters. Part (a) is the classical reduction to Waldschmidt's theorem; compare the treatment of tori in \cite[\S{}4]{bg}. If in addition one scaled value \(q_v^{r/2}\chi_b(v)\) of a W-algebraic character is an algebraic integer, the valuations in Lemma~\ref{lem:sq} give \(|m_\tau(\chi_b)|\le r\). So for such \(\pi\) over \(\Q\) satisfying \cite[Definition 4.2]{fprs}, the width \(w_{\alg}\) is at most the arithmetic weight \(w_{\mathrm{ar}}\) of \cite{fprs}, unconditionally.

\subsection{Nonabelian parameters}

Assume Hypothesis~\ref{hyp:L} \cite{vii,viii,x}. Choose \(L\) as above so that the image \(P_\pi(K_L)\) is connected, and let \(W_b\) be the irreducible constituents of \(P_\pi|_{Z_L}\), of dimensions \(d_b\). Consider, for each \(b\) and each \(\tau\),
\begin{itemize}[leftmargin=2.6em]
\item[{(H1)}] the frequencies of \(W_b\) at \(\tau\) are all equal;
\item[{(H2)}] the angular weights of \(W_b\) at \(\tau\) all have the same parity.
\end{itemize}
Different constituents and different embeddings may differ.

\begin{theorem}\label{thm:convB}
Assume Hypothesis~\ref{hyp:L}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Under (H1), (R) implies that \(\pi\) is W-algebraic.
\item Under (H1), (H2) and Hypotheses~\ref{hyp:G}, \ref{hyp:S}, (T) implies that \(\pi\) is W-algebraic.
\item Under (H2) and Hypothesis~\ref{hyp:G}, if \(\pi\) is W-algebraic then (T\(_r\)) implies that \(\pi\) is of algebraic type of parity \(r\bmod2\).
\end{enumerate}
\end{theorem}
\begin{proof}[Outline]
(a) Apply Lemma~\ref{lem:transc}(a) to \(\omega_b=\det W_b\). (b) The representation \(R_b=W_b^{\otimes d_b}\otimes\omega_b^{-1}\) has zero frequencies and even angular weights, so its traces lie in one number field. As \((\tr W_b)^{d_b}=\omega_b\tr R_b\), each \(\tr W_b(x_{v_j})\) is an algebraic multiple of \(\xi_j(t_b)\), and the proof of Theorem~\ref{thm:convA}(b) applies. (c) The constituents of \(W_b\otimes W_b\) are \(L\)-algebraic. Their largest angular weight at \(\tau\) is twice that of \(W_b\), so the parity \(\eps_b(\tau)\) depends only on the restriction of \(\tau\) to the maximal CM subfield. Choose a Hecke character \(\eta_b\) of that subfield with the same parities and zero frequencies. Then \(W_b\otimes\eta_b^{-1}\) is \(L\)-algebraic, and Lemma~\ref{lem:sq} applies to \(\sum_by_b(v)\tr(W_b\otimes\eta_b^{-1})(x_v)\).
\end{proof}

Conditions (H1) and (H2) hold if every simple factor of \(D\) acting nontrivially on \(P_\pi\) also acts nontrivially on some \(L\)-algebraic parameter \(V\) over some number field. Indeed the Lie algebra of that factor embeds in \(\End(V)\), so the positive reals and \(-1\) in each \(\C^\times\) act trivially on it and therefore act by scalars on each \(W_b\). Examples are inductions \(\Ind_{F'/F}(\sigma\otimes\chi)\) with \(\sigma\) of algebraic type and \(\chi\) any Hecke character. For \(n\le3\) and \(P_\pi(D)\ne1\) there is a single constituent; the parity argument in (c) then extends \cite[Corollary 3.3]{dlp}, which uses the same twisting device for Hilbert modular forms.

\begin{theorem}\label{thm:convC}
Assume Hypothesis~\ref{hyp:L} and let \(\pi\) be arbitrary, satisfying (R).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every Hecke character, over any finite extension, occurring in a mixed tensor power of \(P_\pi\) has vanishing frequencies. In particular \(\pi\) is centered and the frequencies of each \(W_b\) sum to zero at each \(\tau\).
\item \(\pi\) is W-algebraic if and only if at every embedding the positive reals act trivially by conjugation on every simple ideal of the Lie algebra of \(P_\pi(K^\circ)\).
\item The implication ``(R) \(\Rightarrow\) W-algebraic'' holds for all cuspidal representations over all number fields if and only if it holds for centered representations whose parameter maps the compact part of the Langlands group onto a connected simple group of adjoint type acting by its adjoint representation.
\end{enumerate}
\end{theorem}
\begin{proof}[Outline]
(a) follows from Lemma~\ref{lem:transc}(a). For (b), split the generator of the radial flow in \(\Lie P_\pi(K_L)=\mathfrak z\oplus\bigoplus_\lambda\mathfrak g_\lambda\). Its central component is killed by all characters of the image, which occur in mixed tensor powers. For (c), the adjoint action on each \(\mathfrak g_\lambda\subseteq\End(P_\pi)\) is the parameter of a cuspidal representation whose Satake eigenvalues are ratios of those of \(\pi\).
\end{proof}

A Maass form on \(\GL_2/\Q\) with nonzero spectral parameter and image containing \(\mathrm{SU}(2)\) falls under (c), and nothing here reaches it. The note records why several natural approaches fail; for instance, arguments through Galois conjugates of coefficients say nothing when \(E=\Q\). Mixed parities inside one constituent are likewise out of reach, because then no \(L\)-algebraic parameter involves the responsible factor.

\section{Coniveau probes below the maximum}\label{sec:probe}

By \cite[Theorem 4]{p2}, the Hodge-theoretic counterpart of \cite[Theorem 4]{long}, a rational Hodge class \(\alpha\in H^{2p}(X)\) is algebraic if and only if \(\alpha\otimes H^1(E)\subseteq N^pH^{2p+1}(X\times E)\), for any fixed elliptic curve \(E\). Below the maximum this single test splits into two. Complete proofs are in the accompanying note \repo{notes/probe.md}.

\subsection{Strict detection and detection by trace}

Varieties are smooth projective over \(\C\) and coefficients are rational. For \(c\ge0\), \(N^cH^i(X)\) is the sum of the images of correspondences \(H^{i-2c}(Y)\to H^i(X)\); this agrees with geometric coniveau \cite{ak}, \cite[\S{}1]{vial}. The \emph{effective weight} \(e(V)\) of a nonzero subspace \(V\subseteq H^i(X)\) is \(i-2c\) for the largest \(c\) with \(V\subseteq N^c\). It does not increase under correspondences and is subadditive under tensor products. A Hodge class of effective weight at most \(2\) is algebraic.

A \emph{probe} is an algebraically split summand \(M\ne0\) of \(H^m(Z)\), \(\dim Z=m\ge1\), with dual \(M^\vee\subseteq H^m(Z)\). The first cohomology of an abelian variety may be used as a probe with \(m=1\). For \(\ell\equiv m\bmod2\) consider three subspaces of \(\Hdg^p(X)\):
\[
E_j(X)=\{\alpha:e(\alpha)\le j\},\qquad S_\ell(X;M)=\{\alpha:e(\alpha\otimes M)\le\ell\},
\]
\[
T_\ell(X;M)=\{\tr_MF:\ F\in\Hom_{\mathrm{HS}}(M,H^{2p}(X)\otimes M),\ e(\operatorname{im}F)\le\ell\},
\]
where \(\tr_M\) contracts \(\End(M)\). For \(m=1\), \(S_{2k+1}\) consists of the \(\alpha\) with \(\alpha\otimes M\subseteq N^{p-k}\). The \emph{strict} test \(S_\ell\) requires the whole copy \(\alpha\otimes M\) to be supported. The \emph{trace} test \(T_\ell\) requires only that some supported copy have trace \(\alpha\).

\begin{theorem}\label{thm:probe}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(E_{\ell-m}\subseteq S_\ell\subseteq T_\ell\subseteq E_{\ell+m}\).
\item For \(\ell\le2p+m\), \(T_\ell(X;M)\) is the set of images of Hodge classes in \(H^\ell(Y)\otimes M^\vee\) under algebraic correspondences from \(Y\times Z\) to \(X\). The class \(\alpha\) lies in \(S_\ell(X;M)\) if and only if \(\alpha\otimes\mathrm{id}_M=g\varphi\) for an algebraic \(g:H^\ell(Y)\to H^{2p}(X)\otimes M\) and a Hodge map \(\varphi:M\to H^\ell(Y)\).
\item For \(m=\ell=1\) both spaces equal the space of algebraic classes. Enlarging \(M\) by a summand can only shrink \(S_\ell\) and only enlarge \(T_\ell\).
\end{enumerate}
\end{theorem}
\begin{proof}[Outline]
Let \(g:H^\ell(Y)\to H^{2p}(X)\otimes M\) be algebraic with image the part of effective weight at most \(\ell\). By semisimplicity every Hodge map \(F\) into that part is \(g\varphi\). Reading the cycle inducing \(g\) as a correspondence from \(Y\times Z\) to \(X\) gives its adjoint \(g^\flat:H^\ell(Y)\otimes M^\vee\to H^{2p}(X)\), and \(g^\flat\) sends the tensor of \(\varphi\) to \(\tr_M(g\varphi)\). For (c), that tensor is a Hodge class in \(H^2(Y\times Z)\).
\end{proof}

\begin{theorem}\label{thm:exact}
Fix \(M\), \(\ell\) and an even \(j\ge0\). Then \(T_\ell(X;M)\subseteq E_j(X)\) for all \(X\) and \(p\) if and only if, for every \(Y\), every Hodge class in \(H^\ell(Y)\otimes M^\vee\subseteq H^{\ell+m}(Y\times Z)\) has effective weight at most \(j\). In particular:
\begin{enumerate}[label=\textup{(\alph*)}]
\item one step below the maximum, the trace test for a fixed elliptic curve \(E\) detects only algebraic classes on every variety if and only if every copy of \(H^1(E)(-1)\) in \(H^3(Y)\), for every \(Y\), is supported on a divisor;
\item for \(\ell=m\), exactness of the trace test on all varieties is equivalent to algebraicity of all Hodge morphisms \(M\to H^m(Y)\). This condition also implies exactness of the strict test.
\end{enumerate}
\end{theorem}
\begin{proof}
Sufficiency is Theorem~\ref{thm:probe}. For necessity take \(X=Y\times Z\) and \(g(r)=r\otimes\delta\), with \(\delta\) the tensor of \(\mathrm{id}_M\); its adjoint is the projection onto \(H^\ell(Y)\otimes M^\vee\). For (a), a Hodge map \(H^1(E)\to H^3(Y)(1)\) is algebraic exactly when its image lies in \(N^1\), as in \cite[Theorem 8]{voisin11}.
\end{proof}

We know no probe of Hodge level at least two for which (b) has been verified. The source \(Y\) is arbitrary, so results internal to one class of varieties do not suffice.

\subsection{Under the Lefschetz standard conjecture}

\begin{theorem}\label{thm:probeB}
Assume Grothendieck's standard conjecture \(B\) for all smooth projective varieties. Write \(\alpha=\sum_\nu\alpha_\nu\) along the isotypic decomposition of the homological motive \(h^{2p}(X)\). Then \(\alpha\in T_\ell(X;M)\) if and only if for each \(\nu\) with \(\alpha_\nu\ne0\) \emph{some} simple constituent \(P\) of \(\nu\otimes M\) has \(e(P)\le\ell\), and \(\alpha\in S_\ell(X;M)\) if and only if for each such \(\nu\) \emph{every} constituent does. If \(m=1\), each constituent has \(e(P)=e(\nu)\pm1\).
\end{theorem}
\begin{proof}[Outline]
The hypothesis makes the category of homological motives semisimple \cite{kleiman}. Let \(I_\nu\) be an isotypic component and \(Q_\nu\subseteq I_\nu\otimes M\) the sum of the constituents of effective weight at most \(\ell\). The vectors \(a\in I_\nu\) with \(a\otimes M\subseteq Q_\nu\) form a subobject stable under \(\End(I_\nu)\), hence \(0\) or \(I_\nu\). Likewise the image of the contraction \(Q_\nu\otimes M^\vee\to I_\nu\) is \(0\) or \(I_\nu\), and in the second case Hodge classes lift to it. Finally \(\nu\) is a quotient of \(P\otimes M^\vee\), so \(|e(P)-e(\nu)|\le m\).
\end{proof}

\subsection{Divisor-generated correspondences on abelian varieties}

Replace algebraic correspondences by those generated by divisors between abelian varieties built from the simple factors of a fixed \(B\), and coniveau by the resulting filtration. These correspondences are the maps equivariant for the Lefschetz group \(G\) of \(B\) \cite[Theorem 3.2, Proposition 5.7]{milne}, the category is semisimple, and the weight \(e_L(\nu)\) of a simple \(G\)-module is the least \(d\) with \(\nu\subseteq H^1(B)^{\otimes d}\). Write \(E^L,S^L,T^L\) for the analogues and let the probe be \(U=H^1(B_U)\).

\begin{theorem}\label{thm:lefprobe}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(T^L_{2k+1}(X;U)\) is the sum of \(E^L_{2k}(X)\) and the Hodge classes in isotypic components of weight \(2k+2\) on which the Lefschetz group of \(B_U\) acts nontrivially.
\item \(S^L_{2k+1}(X;U)\) is the sum of \(E^L_{2k}(X)\) and the Hodge classes in isotypic components of weight \(2k+2\) on which that group acts by its determinant character \(\Delta_U\). This is possible only if every simple factor of \(B_U\) is of Albert type III.
\item Hence \(S^L_{2k+1}(X;H^1(X))=E^L_{2k}(X)\), except that when all simple factors of \(X\) are of type III and \(2k+2\) is the sum of the dimensions of the distinct ones, the classes transforming by \(\Delta_X\) are added. Classes of this kind were found by Murty \cite{murty}, \cite[Remark 4.9]{milne}.
\end{enumerate}
\end{theorem}
\begin{proof}[Outline]
Over \(\C\), \(G\) is a product of groups \(\mathrm{Sp}(V)\), \(\mathrm O(V)\) and \(\GL(V)\) acting on \(V\), \(V\) and \(V\oplus V^*\) \cite[\S{}2]{milne}. Apply Theorem~\ref{thm:probeB} in this category. Every nontrivial simple module has a neighbor of smaller weight in its tensor product with the generating module, which gives (a). For \(\mathrm{Sp}\) and \(\GL\) the weight is \(\sum_i|\lambda_i|\) and some neighbor always has larger weight. For \(\mathrm O(2n)\) the simple modules are indexed by partitions whose first two columns have total length at most \(2n\), the weight is the number of boxes \cite[Ch.~10]{gw}, and a box can be added to the first row unless the partition is the single column \((1^{2n})\), the determinant. In that case \(\det\otimes V\cong\bigwedge^{2n-1}V\) is simple of weight \(2n-1\).
\end{proof}

So in this calculus a Weil class on a fourfold with endomorphism algebra an imaginary quadratic field lies in \(T^L_3\) and outside \(S^L_3\). The inclusions obtained here persist for true coniveau. For instance:

\begin{corollary}\label{cor:quat}
Let \(A\) be a simple abelian variety of dimension \(2n\) with endomorphism algebra a definite quaternion algebra over \(\Q\), and \(W_D\subseteq H^{2n}(A)\) its \((2n+1)\)-dimensional space of quaternionic Weil classes \cite[Proposition 4.7]{vgv}. Then \(W_D\otimes H^1(A)\subseteq N^1H^{2n+1}(A\times A)\).
\end{corollary}
\begin{proof}
Here \(G_\C=\mathrm O(V_0)\) with \(\dim V_0=2n\) and \(W_D\otimes\C\) is a sum of copies of \(\det V_0\). Thus \(W_D\otimes H^1(A)\) is a sum of copies of \(\bigwedge^{2n-1}V_0\), which occurs in \(H^{2n-1}(A)\), and an equivariant surjection onto it from \(H^{2n-1}(A^r)\) is induced by a divisor-generated correspondence.
\end{proof}

For the related question of which Hodge structures on abelian varieties occur in lower degree see \cite{abdulali}.

\subsection{What effective weight two cannot give}

The note \cite{foaniveau} leaves open whether \(T\subseteq N^3H^8(A)\) implies algebraicity of the Weil plane \(W\) of a Weil eightfold \(A\), where \(T\) is the primitive part of level two inside \(\bigwedge^7V_+\otimes V_+^*\) and its conjugate. Unconditionally, under that hypothesis, contracting \(T\) against \(H^1(A)\) shows that \(\bigwedge^7V_+\) and its conjugate have effective weight at most \(3\), so \(W\subseteq T_3(A;H^1(A))\) and \(W\subseteq N^2H^8(A)\).

\begin{proposition}\label{prop:calc}
Consider a formal calculus in which simple modules of a reductive group \(G\) over \(\C\), with a reductive subgroup \(H\), carry effective weights of the parity of the module, subject to subadditivity under tensor products, invariance under duality, a lower bound by Hodge level, and the rule that a nontrivial module of weight at most \(2\) has no \(H\)-invariants. Given an admissible assignment \(e_0\) and prescribed bounds \(e(\rho_i)\le b_i\) with all \(b_i\ge2\), \(b_i\) of the parity of \(\rho_i\) and at least its level, and \(\rho_i^H=0\) when \(b_i=2\), there is a largest admissible assignment below \(e_0\) obeying the bounds. In the eightfold example with \(G=\GL_8\supseteq H=\mathrm{SL}_8\) and \(e(T_+)\le2\), starting from the Lefschetz weights, it assigns \(4\) to \(\det V_+\).
\end{proposition}
\begin{proof}[Outline]
Take the least total cost of an expression containing \(\rho\) as a constituent of \(\sigma\otimes\bigotimes_t\rho_{i_t}^{\pm}\). Any expression using a prescribed factor costs at least \(2\), with equality only for that factor alone. In the example each factor \(T_\pm\) changes the total degree \(\sum\lambda_i\) by \(6\) at cost \(2\), so reaching degree \(8\) costs at least \(8/3\), hence \(4\) by parity.
\end{proof}

A prescribed bound of \(1\) behaves differently, since two modules of weight one can combine into a module of weight two containing invariants; this is how \cite[Theorems 4 and 6]{p2} work. Proposition~\ref{prop:calc} covers only arguments that use an unknown support through the summand it carries. Without conjecture \(B\) we have no description of \(S_\ell\) on \(X\) alone, and we do not know whether exactness of the strict test on all varieties implies that of the trace test.

\section{The second pole of the transverse approximants}\label{sec:poles}

The pole test of \cite[Proposition 8]{p2} turns a rational matrix \(M\) on a curve, idempotent to order \(N\) at a point of degree \(h\), into an exact projector when its common pole degree \(d\) satisfies \(2d<hN\). The note \cite{adv} relaxed this to \(s_2<hN\), where \(s_2\) also counts two-by-two minors \cite{poles}, and built a family of prescribed jets with least entry cost \(d/h=\tfrac23N+O(1)\) \cite{gaussjet}. Its fourth priority asks how large \(s_2\) is for those jets. The answer is that the relaxed test never applies once \(N\) is large. Full proofs are in the accompanying note \repo{notes/poles.md}. They use only the curve, the operator and the jets produced in \cite{gaussjet}; the preprint inputs behind that construction affect its geometric meaning alone.

\subsection{Measuring \texorpdfstring{\(s_2\)}{s2}}

On the generic spatial curve \(Y/K\), with a point of degree \(h\) over the origin \(o\) and parameter \(t\), the data consist of an \(8\times8\) operator \(A\), self-adjoint for a constant symplectic form \(J\), with even reduced characteristic polynomial \(z^4+az^2+c\), roots \(\pm\lambda_1,\pm\lambda_2\) and the full Galois group of order eight. The target is the formal projector \(Q=\tfrac12(I+f_1A+f_3A^3)\). An \emph{approximant} is any \(M\in\mathrm{Mat}_8(K(Y))\) with \(M\equiv Q\bmod t^N\). Let \(s_k(M)\) be the total of the \(k\) largest polar orders in local Smith form, so that \(s_1=d\).

\begin{theorem}\label{thm:s2}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For the simultaneous Padé approximant constructed in \cite{gaussjet}, \(s_k/h=\tfrac{2k}3N+O(1)\) for \(k\le4\). In particular \(s_2/(hN)\to4/3\).
\item The minimum of \(s_2/h\) is \(\tfrac43N+O(1)\), both over approximants commuting with \(A\) and over approximants self-adjoint for \(J\). The first class contains every approximant with \(d+\deg\Delta(A)<hN\).
\item Every exactly idempotent approximant has \(d/h\ge\tfrac43N-O(1)\).
\item For all large \(N\) no approximant satisfies \(s_2<hN\). Over all approximants the minimum of \(s_2/h\) then lies in \([N,\tfrac43N+O(1)]\).
\end{enumerate}
\end{theorem}

\begin{proof}[Outline]
Extend constants to an algebraic closure and work on the splitting cover \(Z\) of \(Y\), dividing all degrees by \(\deg(Z/o)\). Let \(\Pi_r\) be the rank-two spectral idempotents of \(A\), \(B=2M-I\), \(\beta_r=\tfrac12\tr(\Pi_rB)\), \(\delta_i=\tfrac12(\beta_{\lambda_i}-\beta_{-\lambda_i})\) and \(\sigma_i=\tfrac12(\beta_{\lambda_i}+\beta_{-\lambda_i})\). At each point over \(o\), \(\beta_r\) is congruent to a sign \(\eta_r=\pm1\) with \(\eta_{-r}=-\eta_r\). The functions \(1,\delta_1,\delta_2\) transform by distinct characters. If they have a common pole bound of size \(D\) and the \(\delta_i\) match their signs to order \(\nu\), the Wronskian inequality used in \cite{gaussjet} gives \(D\ge\tfrac23\nu-O(1)\). Counting zeros of \(\beta_r^2-1\) gives each \(\beta_r\) pole degree at least \(\tfrac N2-O(1)\).

(a) Over \(Z\), \(B\) is diagonal with entries \(\pm\delta_1,\pm\delta_2\), each twice. The four largest polar orders at every point therefore equal the larger of those of \(\delta_1,\delta_2\), whose total is \(\tfrac23N+O(1)\).

(b) Let \([A,M]=0\) and order the local polar orders of the \(\beta_r\) as \(x_1\ge\dots\ge x_4\). Each is at most the polar order of some eigenvalue of \(B\) on the corresponding plane, so \(x_1+x_2\) is at most the local contribution to \(s_2\). If \(\sigma_1=0\), then \(x_1=x_2\) and the bound \(\tfrac23N\) doubles. Otherwise \(\sigma_1\) vanishes to order \(N\), the total of \(x_1\) is at least \(N-O(1)\), and summing the pointwise inequality \(\sum_{i\le4}x_i+2x_1\le3(x_1+x_2)\) gives \(3s_2/h\ge4\cdot\tfrac N2+2N-O(1)\). If \(M\) is self-adjoint, \(JM\) is alternating, its Smith orders come in equal pairs, and \(s_2=2d\ge\tfrac43hN-O(h)\).

(c) Put \(\cS=2Q-I\) and \(\Theta=B-\cS\in t^N\mathrm{Mat}_8\). Since \(B^2=\cS^2=I\) we have \(\cS\Theta+\Theta\cS=-\Theta^2\), and \(\Pi_r\) commutes with \(\cS\). Hence \(2\eta_r\tr(\Pi_r\Theta)=-\tr(\Pi_r\Theta^2)\), so the \(\beta_r\) match their targets to order \(2N\).

(d) The inequality \(s_2<hN\) forces exact idempotence \cite{poles}, which contradicts (c) for large \(N\).
\end{proof}

The mechanism in (c) is general. If an exact involution agrees with another to order \(N\), its diagonal blocks in the eigen-decomposition of the latter agree to order \(2N\). Whether the unrestricted minimum in (d) equals \(\tfrac43N\) is open. For a general matrix a single polar direction of rank one can give poles to all four \(\beta_r\), and we know of no construction below \(\tfrac43N\).

\subsection{An exact slope inside a fixed algebra}

The slopes \(7/8\), \(3/4\) and \(2/3\) found in \cite{gaussjet} are instances of one formula.

\begin{theorem}\label{thm:slope}
Let \(Y\) be a smooth projective curve over an algebraically closed field of characteristic zero, \(F\) its function field, \(P\in Y\), and \(\cA\) a finite étale \(F\)-algebra, split by a Galois extension with group \(G\) acting on the set \(\Omega\) of geometric points of \(\cA\). An idempotent of \(\cA\otimes\widehat F_P\), the \emph{seed}, is given by an indicator \(\eps:\Omega\to\{0,1\}\) relative to one fixed place over \(P\). Put \(v=\eps-\bar\eps\), with \(\bar\eps\) the average of \(\eps\) on each \(G\)-orbit, and \(m=\dim\operatorname{span}\{gv:g\in G\}\). Measure \(f\in\cA\) by the sum over \(Y\) of the largest polar order of its components, normalized to \(Y\). Then the least such cost of an \(f\) congruent to the seed modulo \(t^N\) is
\[
\frac{m}{m+1}\,N+O(1).
\]
\end{theorem}
\begin{proof}[Outline]
At the \(g\)-translate of the fixed place the target is \(g\eps\). Centre the components of \(f\) on each orbit. A constant linear relation among them annihilates every \(gv\), so they span at least \(m\) dimensions, none constant, and the Wronskian bound gives slope at least \(m/(m+1)\). Conversely the \(G\)-module spanned by the \(gv\) descends to an \(m\)-dimensional \(F\)-subspace of \(\cA\) whose completion contains the centred seed. Simultaneous Padé approximation in that subspace, realized as an elementary modification of a rank \(m+1\) bundle on \(Y\), attains the slope. As in \cite{gaussjet}, the lower bound and Serre duality ensure that the denominator can be taken nonvanishing at \(P\).
\end{proof}

Inside a fixed commutative algebra there is thus a dichotomy. Either an exact lift exists and the cost is bounded, or the cost grows with one of the slopes \(\tfrac12,\tfrac23,\tfrac34,\dots\), so that no slope strictly below the threshold of \cite[Proposition 8]{p2} occurs. The same formula holds for a central seed in a fixed semisimple algebra whose centre is unramified at \(P\), minimized over all idempotent jets, by passing to normalized reduced traces. If \(G\) is doubly transitive, every nonconstant seed has \(m=|\Omega|-1\). For the even quartic pattern above, whatever group preserves the pairs, all \(gv\) are odd under negation, so \(m\le2\) and only the slopes \(0,\tfrac12,\tfrac23\) occur. The exponent and the use of Wronskians are familiar from Hermite--Padé approximation \cite{chud}. What is added is the identification of \(m\) and the matching lower bound over the whole algebra. The theorem is stated at a single point; for the \(h\) conjugate points of \cite{gaussjet} the same computation applies after summing over them.

\section{Brauer thresholds in arbitrary odd Galois extensions}\label{sec:brauer}

The three-stage theorem of \cite{adv,thr} prescribes, over each point \(t\) of a fixed base, when the corresponding section is locally represented, when an adelic representative survives the étale Brauer--Manin obstruction, and which rational points exist. Its proof reads the global subgroup \(\Gal(K/M)\) off a single completion, and therefore assumes that one prime, \(31\), has a unique place above it in every layer. That hypothesis fails for most extensions, in particular for the locally cyclic realizations of arbitrary \(5\)-groups in \cite[Proposition 5]{p3}. There the local stage obeys a strict locality constraint \cite[\S{}2]{p3}, \cite[\S{}7]{design}. We show that the Brauer stage obeys none.

\subsection{Statement}

Let \(K/\Q\) be Galois with group \(G\) of odd order. For \(D\le G\) write \(M=K^D\). For a rational prime \(v\) let \(D_v\le G\) be a decomposition group. A \emph{family} is a set of subgroups of \(G\) closed under conjugation and under passage to subgroups. A family \(\cP\) is \emph{locally determined} if \(H\in\cP\) whenever \(H\cap gD_vg^{-1}\in\cP\) for all finite places \(v\) and all \(g\in G\). (Real places have trivial decomposition group.)

Let \(B=\prod_{i=1}^nB_i\) be a product of smooth projective geometrically connected curves of genus at least two over \(\Q\) with \(B(K)=B(\Q)=T\) finite and nonempty. For a morphism \(f:Y\to B\), a finite étale cover \(B'\to B_M\) and \(u\in B'(M)\) over \(t\in T\), put \(Y'=Y\times_BB'\). An \emph{adelic lift} of \(u\) is a point of \(Y'(\A_M)\) projecting to \(u\) at every finite place and into the component of \(u\) at every real place.

\begin{theorem}\label{thm:brauer}
Let \(n\ge3\). For each \(t\in T\) let \(\cP_t\) be a locally determined family, \(\cR_t\subseteq\cP_t\) an arbitrary family, and \(C_t\) a finite \(G\)-set all of whose point stabilizers lie in \(\cR_t\). There exist a smooth projective geometrically connected \(n\)-fold \(Y/\Q\) with ample cotangent bundle and a finite flat morphism \(f:Y\to B\), étale over \(T\) and inducing an isomorphism of arithmetic fundamental groups, such that for every \(M=K^D\subseteq K\) and every \((B',u)\) over \(t\) as above:
\begin{align*}
Y'_u(M)&=C_t^{D},\\
Y'_u(M_w)\ne\varnothing\ \text{for all }w&\iff D\in\cP_t,\\
\text{some adelic lift of }u\text{ lies in }Y'(\A_M)^{\et,\Br}&\iff D\in\cR_t .
\end{align*}
The last equivalence holds equally with the ordinary Brauer--Manin set. The bijections on points are compatible with extension of \(M\) and with morphisms of pointed covers.
\end{theorem}

\begin{proposition}[Converse]\label{prop:converse}
Let \(f:Y\to B\) be any finite morphism from a smooth projective geometrically connected variety inducing an isomorphism of arithmetic fundamental groups. For \(t\in T\) put \(C_t=Y_t(K)\), let \(\cP_t=\{D: Y_t\text{ has points over every completion of }K^D\}\) and \(\cR_t=\{D:\text{some adelic lift of }t\text{ lies in }Y(\A_{K^D})^{\et,\Br}\}\). Then \((\cP_t,\cR_t,C_t)\) satisfies the hypotheses of Theorem~\ref{thm:brauer}.
\end{proposition}
\begin{proof}
Conjugation invariance is transport of structure. That \(\cP_t\) is a locally determined family is \cite[\S{}7]{design}: the completion of \(K^H\) at the place cut out by \(gD_vg^{-1}\) equals that of the fixed field of the intersection. A rational point gives a surviving adelic lift, and an adelic lift gives a point over every completion. It remains to see that survival passes from \(M\) to \(M'\supseteq M\). For the ordinary obstruction and \(\beta\in\Br(Y_{M'})\), the sum over \(w'\mid w\) of \(\inv_{w'}\beta(y_w)\) is \(\inv_w(\cores_{M'/M}\beta)(y_w)\). For the étale obstruction use the criterion of \cite[Part VI]{thr}, whose proof does not depend on the dimension: survival of some adelic lift of \(t\) over \(M\) is equivalent to the existence, for each member \((B_m,u_m)\) of a cofinal tower of pointed product covers defined over \(\Q\), of an ordinary survivor over \(u_m\) on \(Y\times_BB_m\). Each of these conditions passes to \(M'\) by the same corestriction identity.
\end{proof}

So over the subfields of \(K\) the three layers of data are completely independent, apart from nesting and the unavoidable locality of the first. In a locally cyclic extension with noncyclic \(G\), for example, every section can be locally represented over \(\Q\) while the Brauer obstruction disappears exactly on any prescribed upwardly closed set of subfields.

\begin{corollary}\label{cor:unmarked}
Suppose moreover that \(B_i(\A_M)^{\mathrm{f\text{-}ab}}_\bullet=B_i(M)\) for all \(i\) and all \(M\subseteq K\). Then on every geometrically connected \(Y'\) as in Theorem~\ref{thm:brauer}, the Selmer sections are those of the \(u\) with \(D\in\cP_t\), finite descent is nonempty exactly when such a \(u\) exists, and \(Y'(\A_M)^{\et,\Br}\ne\varnothing\) exactly when some \(u\) has \(D\in\cR_t\). For \(Y_M\) the same holds for ordinary Brauer--Manin.
\end{corollary}
\begin{proof}
Identical to \cite[Part V]{thr}. Every negative test in our construction takes place at finite places, where distinct points of \(B\) induce distinct local sections.
\end{proof}

Theorem~\ref{thm:brauer} itself uses no recent preprint. For abelian \(K\) of \(5\)-power degree inside the tower of \cite{p3}, the hypothesis on \(B\) and that of Corollary~\ref{cor:unmarked} are supplied unconditionally by \cite[Part V]{thr}.

\subsection{An example}\label{sec:example}

Let \(A_q\) denote the cyclic quintic field of conductor \(q\) and \(K=A_{31}A_{191}\), so \(G\cong\F_5^2\). Each conductor splits completely in the other field, hence every decomposition group is cyclic. Both conductors are \(3\bmod4\), so \(K\) lies in the tower of \cite[\S{}6]{p3}, the maximal pro-\(5\) extension of \(\Q\) unramified outside \(5\) and a set of primes \(q\equiv1\bmod5\) containing all those with \(q\equiv3\bmod4\). Take one base point, \(\cP\) all subgroups, \(\cR\) all proper subgroups, \(C=\varnothing\). No locally determined family equals \(\cR\). Nevertheless Theorem~\ref{thm:brauer} gives \(Y\) with local points everywhere over \(\Q\), empty Brauer--Manin set over \(\Q\) above \(t\), and survivors over each of the six quintic fields.

Normalize discrete logarithms so that Frobenius is \((4,0)\) at \(v_1=41\) and \((0,1)\) at \(v_2=61\). Use a single class \(\alpha\) of order two on an auxiliary surface over \(\Q\), and record its invariant as a bit. The rule imposed on the available local points is:
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
local group at the place & full \(\langle(1,0)\rangle\) resp.\ \(\langle(0,1)\rangle\) & trivial\\
\midrule
above \(41\) & \(\{1\}\) & \(\{0,1\}\)\\
above \(61\) & \(\{0\}\) & \(\{0,1\}\)\\
elsewhere & \(\{0\}\) & \(\{0\}\)\\
\bottomrule
\end{tabular}
\end{center}
Over \(\Q\) the sum is forced to be \(1\). In \(A_{191}=K^{\langle(1,0)\rangle}\) the prime \(41\) splits into five places, each contributing \(1\), and \(61\) is inert; the single place above \(61\) is flexible and absorbs the odd total. In \(A_{31}\) and in the four diagonal quintic fields every place above \(41\) has trivial local group, so the zero pattern is admissible. Concretely one may take \(\alpha=(17,f(x))\) on a conic bundle \(y^2-17z^2=f(x)g(x)\): the number \(17\) is a square in \(\Q_2\) and a nonsquare modulo \(41\) and \(61\), and the single class needed over \(A_{191}\) is \((17,\,41\cdot61)\). Section~\ref{sec:build} makes the construction systematic, and \repo{checks/check.py} produces \(f\) and \(g\) of degree ten for this example.

Two features of this rule persist in general. A single class of order two is evaluated at places belonging to a generating set of the subgroup to be excluded, so that the conjunction ``every generator is present'' becomes the parity of a single sum, with no appeal to counting places. And the rule is attached to places of an intermediate field rather than to rational primes.

\begin{remark}[Classes pulled back from \(\Q\)]\label{rem:gassmann}
The second feature has the following motivation. Suppose \(W/\Q\) carries finitely many classes in \(\Br(W)\), \(A\to W\) is a finite étale \(\Q\)-scheme with points, \(N/K\) is Galois over \(\Q\) and splits \(A\), and all primes \(v\) at which some evaluation on \(A\) can be nonzero are unramified in \(N\). Whether some choice \(x_w\in A(M_w)\) has zero total invariant against these classes then depends only on the isomorphism class of the permutation module \(\Q[G/D]\). Indeed, if \(\varphi\in\Gal(N/\Q)\) is a Frobenius at \(v\) with image \(\sigma\), the places of \(K^D\) above \(v\) correspond to \(\langle\sigma\rangle\)-orbits on \(G/D\), an orbit of length \(m\) has local generator conjugate to \(\varphi^m\) in \(\Gal(N/\Q)\), and the evaluation set at that place is determined by this conjugacy class. Gassmann-equivalent subgroups, which exist inside \(p\)-groups for odd \(p\) \cite[Example 1.4]{suth}, are therefore indistinguishable by such designs. The construction below evaluates classes that are defined only after base change to \(M\).
\end{remark}

\section{Construction}\label{sec:build}

Throughout, a \emph{bit} is an element of \(\tfrac12\Z/\Z\), written \(0\) or \(1\). All auxiliary number fields introduced below have even relative degree, so none embeds in \(K\). Restriction of a bit along a local extension of odd degree preserves it, and a nonsquare remains a nonsquare.

\subsection{Tests attached to excluded subgroups}

For each \(t\) let \(\cJ_t\) contain one representative of each conjugacy class of minimal members of \(\cP_t\setminus\cR_t\). Since both families are downward closed, for \(D\in\cP_t\) we have \(D\notin\cR_t\) if and only if \(D\) contains a conjugate of some \(H_0\in\cJ_t\). Put \(\cJ=\bigcup_t\cJ_t\). To each \(H_0\in\cJ\) we attach the following \emph{test}.

Let \(E=K^{H_0}\). Choose \(g_1,\dots,g_s\) generating \(H_0\), with \(s=1\) and \(g_1=1\) if \(H_0=1\), and put \(\Delta_i=\langle g_i\rangle\). By Chebotarev choose distinct odd primes \(v_i\) unramified in \(K\) and places \(\tilde v_i\) of \(K\) with decomposition group \(\Delta_i\). The place \(u_i=\tilde v_i|_E\) has \(E_{u_i}=\Q_{v_i}\). Set \(\eps_1=1\) and \(\eps_i=0\) for \(i>1\).

Consider an \(E\)-algebra \(F'\) which is a finite extension of some completion \(E_u\) and embeds into the completion of \(K\) at a place over \(u\). Let \(\Lambda(F')\le H_0\) be the image of \(G_{F'}\), defined up to conjugacy. The \emph{admissible} bits at \(F'\) are
\[
I(F')=\begin{cases}\{\eps_i\}& u=u_i\text{ and }|\Lambda(F')|=|\Delta_i|,\\ \{0,1\}& u=u_i\text{ and }|\Lambda(F')|<|\Delta_i|,\\ \{0\}&\text{otherwise}.\end{cases}
\]
If \(F'\subseteq F''\) then \(I(F')\subseteq I(F'')\). For \(E\subseteq F\subseteq K\) and a place \(w\) of \(F\) write \(I(w)=I(F_w)\).

\begin{lemma}\label{lem:rule}
Let \(E\subseteq F=K^J\subseteq K\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(J=H_0\), every \(I(w)\) is a singleton and the sum of the admissible bits over all places of \(F\) is \(1\).
\item If \(J<H_0\), there is a choice of bits \(\beta_w\in I(w)\) with sum \(0\).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is immediate. (b) Some \(g_i\notin J\). At \(w=\tilde v_i|_F\) the group \(\Lambda(F_w)=J\cap\Delta_i\) is smaller than \(\Delta_i\). Take the forced bit wherever \(I(w)\) is a singleton, \(0\) at the other flexible places, and use \(w\) to correct the parity.
\end{proof}

\subsection{A conic bundle through prescribed classes}

\begin{lemma}[Interpolation]\label{lem:interp}
Let \(E\) be a number field. Let \((F_k,b_k)_{1\le k\le r}\) be finitely many pairs with \(F_k/E\) finite and \(b_k\in F_k^\times\). There are monic \(f,g\in E[x]\) of the same even degree, with \(fg\) separable, and elements \(x_k\in F_k\) such that \(f(x_k)=g(x_k)=b_k\).
\end{lemma}
\begin{proof}
Choose primitive elements \(x_k\) of \(F_k/E\) with pairwise distinct minimal polynomials \(m_k\), put \(m=\prod m_k\) (\(m=1\) if \(r=0\)) and let \(\rho\in E[x]\) be the remainder with \(\rho(x_k)=b_k\); it is prime to \(m\). Fix an even \(N\ge\deg m+2\) and consider \(P_c=\rho+m\,(x^{N-\deg m}+c)\) for \(c\in E\). The pencil \(P_c=P_0+cm\) has no common zero, and \(-P_0/m\) is a nonconstant rational function on \(\PP^1\). For \(c\) outside its finitely many critical values \(P_c\) is squarefree. Two distinct such \(c\) give coprime \(f=P_c\), \(g=P_{c'}\).
\end{proof}

Let \(V=V_{a,fg}\) be the standard smooth projective model of \(y^2-az^2=f(x)g(x)\), a conic bundle over \(\PP^1\) \cite[\S{}6.3]{berg}. It becomes rational over \(E(\sqrt a)\), so it is geometrically simply connected. The quaternion algebra \(\alpha=(a,f(x))=(a,g(x))\) extends to \(\Br(V)[2]\) \cite[Theorem 6.5]{berg}. Let \(o\in V(E)\) be the point \((y:z:1)=(1:0:1)\) over \(x=\infty\); then \(\alpha(o)=(a,1)=0\). Over each \(x_k\) the fibre conic \(y^2-az^2=b_k^2\) has the point \((b_k,0)\), and \(\alpha\) takes the value \((a,b_k)\) there.

\begin{lemma}[Support]\label{lem:support}
Suppose \(a\) is a square at every real and every dyadic place of \(E\). There is a finite set \(\Sigma(V)\) of finite places of \(E\) such that \(\alpha\) vanishes on \(V(F')\) for every finite extension \(F'\) of \(E_u\) with \(u\notin\Sigma(V)\).
\end{lemma}
\begin{proof}
At real and dyadic places there is nothing to prove. Let \(\Sigma(V)\) consist of the other places where \(a\) is not a unit, some coefficient of \(f\) or \(g\) is not integral, or \(fg\) is inseparable in reduction. Elsewhere \(E_u(\sqrt a)/E_u\) is split or unramified. At a point over \(x\in F'\), either \(x\) is integral and one of \(f(x),g(x)\) is a unit, or \(v(x)<0\) and \(v(f(x))\) is even; in both cases the corresponding quaternion algebra splits. Over \(\infty\) use \(f(x)/x^{\deg f}\). Compare \cite[\S{}8]{berg}.
\end{proof}

For Theorem~\ref{thm:brauer} we never need the rest of \(\Br(V)\), because survival will be organized around single global points.

\subsection{Points over the surviving fields}

Let \(\cH_t\) be a set of representatives for the maximal members of \(\cR_t\) modulo conjugacy. Assign each orbit \(G/I\) of \(C_t\) to one \(H\in\cH_t\) containing a conjugate of \(I\), replacing \(I\) by that conjugate. For \(H\in\cH_t\) and \(H_0\in\cJ_t\) write \(E\otimes_\Q K^H=\prod_OF_O\). Each \emph{slot} \(F_O\) is \(K^{J_O}\) with \(J_O=g^{-1}Hg\cap H_0\) for a double coset representative \(g\), and \(J_O\ne H_0\) since \(H\in\cR_t\). Fix bits \((\beta_{O,w})\) as in Lemma~\ref{lem:rule}(b).

We now build \(V=V_{H_0}\). By weak approximation take \(a\in E^\times\) which is a nonsquare in every \(E_{u_i}\) and a square at every real and dyadic place. Collect the following demands \((F_k,b_k)\).
\begin{itemize}
\item For every \(t\) with \(H_0\in\cJ_t\), every \(H\in\cH_t\) and every slot \(F_O\) whose chosen bits are not all zero: an element \(b\in F_O^\times\) such that \((a,b)\) has exactly those local invariants. It exists because the places \(u_i\) do not split in \(E(\sqrt a)\) and the number of ones is even, by the reciprocity law for the Brauer group and the description of \(\Br(F_O(\sqrt a)/F_O)\).
\item One auxiliary demand. Let \(L_0=E(\sqrt{r_0})\) be a quadratic extension split at \(u_1\), and \(b_0\in L_0^\times\) with \((a,b_0)\) ramified exactly at the two places of \(L_0\) above \(u_1\).
\end{itemize}
Apply Lemma~\ref{lem:interp} to obtain \(V\), \(\alpha\), \(o\), and put \(W_{H_0}=\Res_{E/\Q}V\), \(W=\prod_{H_0\in\cJ}W_{H_0}\) (a point if \(\cJ\) is empty). For \(H\in\cH_t\) let \(Q_{t,H}\in W(K^H)\) be the point whose coordinate in each slot of each test in \(\cJ_t\) is the interpolated point, or \(o\) when the bits vanish, and whose coordinate is \(o\) in all other tests.

\subsection{The controlled primes and auxiliary marks}

Let \(S\) be a finite set of rational primes containing every prime ramified in \(K\), every \(v_i\) and every prime below \(\bigcup\Sigma(V_{H_0})\), and, for each cyclic subgroup \(\langle g\rangle\le G\) up to conjugacy, at least one unramified prime with Frobenius in the class of \(g\).

We use three kinds of quadratic (or biquadratic) extensions of a field \(F_1\subseteq K\), all produced by weak approximation for square classes.
\begin{itemize}
\item \emph{Selective}: for a place \(w_0\) of \(F_1\) above \(S\), a quadratic extension split at \(w_0\) and nonsplit at every other place of \(F_1\) above \(S\) (and at one further place if there is no other).
\item \emph{Covering}: finitely many quadratic extensions of \(F_1\), each nonsplit at all places above \(S\), such that at every place of \(F_1\) outside \(S\), including the real ones, at least one splits. As in \cite[\S{}3]{design}, take \(c_1,c_2,c_1c_2\) with \(c_1,c_2\) totally positive and of independent square classes at each place above \(S\); this covers all but finitely many further places, which a second such triple, with its first entry a square there, then covers.
\item \emph{Free}: the extensions by \(\sqrt{13},\sqrt{17},\sqrt{221}\), one of which splits at every completion \cite[\S{}3]{p3}.
\end{itemize}
A point of \(\Spec F_1(\sqrt r)\) over a completion \(M_w\), or over any field between \(E_u\) and a completion of \(K\), exists only through embeddings at which \(r\) is a square.

\paragraph{Marks for one test.} Let \(A_{H_0}\) be the following finite étale \(E\)-scheme with an \(E\)-morphism to \(V\). First, \(\Spec L_1\) where \(L_1=L_0(\sqrt{r_1})\) is split at both places above \(u_1\) and nonsplit at all other places of \(L_0\) above \(S\), sent to the interpolated point over \(L_0\). Second, for each place \(u\ne u_1\) of \(E\) above \(S\), a selective extension of \(E\) at \(u\), sent to \(o\). Third, a covering family over \(E\), sent to \(o\).

\begin{lemma}\label{lem:marks}
Let \(F'\) be as in the definition of \(I(F')\), of odd degree over \(E_u\). Then \(A_{H_0}(F')\ne\varnothing\), and every point of \(A_{H_0}(F')\) has \(\alpha\)-value in \(I(F')\); this value is \(\eps_i\) if \(u=u_i\) and \(0\) otherwise.
\end{lemma}
\begin{proof}
If \(u\) lies above \(S\), the available marks are exactly those selected for \(u\); they are reached through places of local degree one over \(u\), so the value is \(1\) for \(u=u_1\) and \(0\) otherwise. If \(u\) lies outside \(S\), a covering mark is available and Lemma~\ref{lem:support} applies. The bit \(\eps_i\) lies in \(I(F')\) for every \(F'\) over \(u_i\).
\end{proof}

\paragraph{Marks for the local stage.} For \(t\) with \(\cJ_t\ne\varnothing\) let \(\Theta_t\) be the disjoint union over \(\Q\) of a covering family over \(\Q\) and, for each \(v\in S\) and each \(\Lambda\le D_v\) maximal among subgroups of \(D_v\) belonging to \(\cP_t\) (one per \(D_v\)-class), the selective extension of \(K^\Lambda\) at \(\tilde v|_{K^\Lambda}\), where \(\tilde v\) is the place of \(K\) defining \(D_v\). For \(w\mid v\in S\) a place of \(M=K^D\) with local group \(\Lambda_w\le D_v\), one has \(\Theta_t(M_w)\ne\varnothing\) if and only if \(\Lambda_w\in\cP_t\). Outside \(S\), \(\Theta_t(M_w)\ne\varnothing\) always.

\subsection{Assembly}\label{sec:assembly}

Over each \(t\in T\) prescribe the following finite étale \(\Q\)-scheme \(\cA_t\) with a morphism \(\cA_t\to W\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Positive marks.} For each \(H\in\cH_t\), the free extensions of \(K^H\) and the fields \(K^I\) of the orbits assigned to \(H\), all sent to \(Q_{t,H}\).
\item \emph{Neutral marks.} If \(\cJ_t\ne\varnothing\), the product \(\Theta_t\times\prod_{H_0\in\cJ_t}\Res_{E/\Q}A_{H_0}\), mapped to \(W\) by the given maps on the factors in \(\cJ_t\) and by \(o\) on the others.
\end{enumerate}
If \(\cP_t=\varnothing\) there are no marks. Only the fields \(K^I\) in (i) have points over \(K\).

\begin{lemma}\label{lem:adm}
Let \(M=K^D\), \(w\) a place of \(M\), \(H_0\in\cJ_t\), and \(y\in\cA_t(M_w)\). In every slot \(F'\) of \(E\otimes_\Q M_w\), the bit given by \(\alpha\) on the \(W_{H_0}\)-coordinate of \(y\) lies in \(I(F')\).
\end{lemma}
\begin{proof}
Each such \(F'\) is an odd-degree extension of some \(E_u\) inside a completion of \(K\). For neutral marks apply Lemma~\ref{lem:marks}. A positive mark over \(M_w\) determines an embedding \(K^H\to M_w\), and its coordinate is the image of \(Q_{t,H}\). The slot \(F'\) receives a unique slot \(F_O\) of \(K^H\), through a place \(w_O\), so \((F_O)_{w_O}\subseteq F'\) with odd index. The bit is \(\beta_{O,w_O}\in I(w_O)\subseteq I(F')\).
\end{proof}

\paragraph{The host.} Apply the geometric lemma of \cite[Part III]{thr} (see also \cite{geocuts}) in \(X=B\times Z\times W\times\PP^{N_0}\), where \(Z\) is a smooth simply connected \(2n\)-fold with ample cotangent bundle and a rational point \(z\). That lemma allows any smooth projective geometrically simply connected factor in place of its conic bundle. Embed each \(\cA_t\) in the fibre over \(t\) using \(z\), its map to \(W\) and distinct positions in \(\PP^{N_0}\), and cut by \(\dim(Z\times W)+N_0\) sections of a high power of a very ample bundle through these points. For a tuple in a nonempty Zariski open set the intersection \(Y\) is smooth, geometrically connected, has ample cotangent bundle, and \(f:Y\to B\) is finite flat, étale over \(T\), and an isomorphism on arithmetic fundamental groups.

At each \(v\in S\) impose in addition the nonempty \(v\)-adic open condition of \cite[Part III]{thr}, in the form for several primes and odd Galois extensions given in \cite[last paragraph]{towertest}: for every \(t\) and every completion \(F\) above \(v\) of a subfield of \(K\),
\[
Y_t(F)=\cA_t(F).
\]
Choose a rational tuple in all these opens by weak approximation. As \(S\ne\varnothing\), also \(Y_t(M)=\cA_t(M)\) for \(M\subseteq K\). This gives the assertion on rational points, on \(Y\) and on every pointed cover.

\subsection{Verification}

Fix \(M=K^D\), \(t\), and \((B',u)\) over \(t\). The fibre \(Y'_u\) is identified with \(Y_{t,M}\).

\paragraph{Local stage.} Suppose \(D\in\cP_t\). If \(\cJ_t=\varnothing\) then \(D\in\cR_t\) and the free marks belonging to some \(H\supseteq D\) (up to conjugacy) serve. Otherwise \(\Theta_t\) and every factor \(\Res_{E/\Q}A_{H_0}\) have \(M_w\)-points at all \(w\), the latter by Lemma~\ref{lem:marks} applied slotwise; at real places the covering families serve. Suppose \(D\notin\cP_t\). Some \(J=D\cap gD_vg^{-1}\) is not in \(\cP_t\). If \(v\notin S\) then \(J\) is cyclic and we replace \(v\) by a prime of \(S\) whose decomposition group is conjugate to \(J\); a suitable place \(w\) of \(M\) above it again has local group conjugate to \(J\). At the resulting place \(w\) above \(S\) there is no neutral mark, since \(\Theta_t(M_w)=\varnothing\), and no positive mark, since one would put a conjugate of \(J\) inside some member of \(\cR_t\).

\paragraph{Obstruction.} Suppose \(D\in\cP_t\setminus\cR_t\) and let \(H_0\in\cJ_t\) have a conjugate in \(D\). Choose a slot \(F_O\) of \(E\otimes M\) equal to \(E\); it makes \(F_O\) an extension of \(M\). The factor of \((W_{H_0})_M\) indexed by \(O\) is \(\Res_{F_O/M}V_{F_O}\). Pull \(\alpha\) back along the projection \((W_{H_0})_{F_O}\to V_{F_O}\) and put
\[
\gamma=\cores_{F_O/M}\,(\mathrm{pr}_O^*\alpha)\in\Br\bigl((W_{H_0})_M\bigr).
\]
For a point of \(W_{H_0}(M_w)\) with slot coordinates \(y_{w'}\), \(w'\mid w\) running over places of \(F_O\),
\[
\inv_w\gamma(y)=\sum_{w'\mid w}\inv_{w'}\alpha(y_{w'}),
\]
because local corestriction preserves invariants. Pull \(\gamma\) back to \(Y'\). For any adelic lift of \(u\), Lemma~\ref{lem:adm} and exactness over \(S\) show that the summand at \(w'\) lies in \(I(w')\) when \(w'\) is above \(S\); elsewhere it vanishes by Lemma~\ref{lem:support}. By Lemma~\ref{lem:rule}(a) the total is \(\tfrac12\).

\paragraph{Survival.} Suppose \(D\in\cR_t\) and fix an embedding \(K^H\to M\) with \(H\in\cH_t\). At each place choose a free mark belonging to this \(H\). Exactly as in \cite[Part IV]{thr}: every finite torsor under consideration comes from \(B'\), its twist by the fibre at \(u\) has a rational point \(u''\) over \(u\) on a geometrically connected component \(B''\), and for \(n\ge3\) weak Lefschetz and the Kummer sequence give a surjection \(\Br(B''\times Z\times W\times\PP^{N_0})\to\Br(Y\times_BB'')\). In the ambient product the lifted tuple moves only in the fibre \(\{u''\}\times\{z\}\times\{Q_{t,H}\}\times\PP^{N_0}\), which is a projective space over \(M\). Every ambient class restricts to a constant class there, and reciprocity applies. The same tuple serves all torsors.

This proves Theorem~\ref{thm:brauer}.

\subsection{Surfaces}

The positive marks for a fixed \(H\) share one point of \(W\). This permits the same statement in dimension two, with the contracted fibres of \cite{adv,surfgeom}.

\begin{proposition}\label{prop:surface}
Let \(n=2\) and keep the other hypotheses of Theorem~\ref{thm:brauer}. The three conclusions hold for a smooth projective geometrically connected surface \(Y/\Q\) with ample cotangent bundle and a morphism \(f:Y\to B\) inducing an isomorphism of arithmetic fundamental groups, finite flat over \(B\setminus T\).
\end{proposition}
\begin{proof}
Keep \(W\), \(S\), the points \(Q_{t,H}\) and the neutral marks. Choose an odd prime \(\ell\) not dividing \(|G|\). For \(H\in\cH_t\) let \(k=K^H\) and pick cyclic extensions \(k_2/k\) of degree \(2\) and \(k_\ell/k\) of degree \(\ell\), both inert at every place of \(k\) above \(S\); for \(k_\ell\) take the compositum with a cyclic extension of \(\Q\) of degree \(\ell\) and prime conductor in which the primes of \(S\) are inert, which exists by Chebotarev in \(\Q(\mu_\ell,\{v^{1/\ell}\}_{v\in S})\). Let \(\cW_H\) be the union of the positive marks for \(H\), \(\Spec k_2\) and \(\Spec k_\ell\), realized as the zeros of a squarefree \(h\in k[x]\). Form over \(k\) the curve \(\Gamma_H\) of \cite[\S{}1]{surfgeom}: the union of \(y^2=h(x-\lambda y)\) for \(\lambda\) the two conjugates of a generator of \(k_2\) and \(y^3=h(x-\lambda y)\) for \(\lambda\) the \(\ell\) conjugates of a generator of \(k_\ell\), partially normalized so that the components meet only at the marks. Each geometric component is smooth of genus at least two. By the transfer argument there, every degree-zero cycle on \(\cW_H\), after any extension of \(k\) and in any proper host, is killed by \(4\) and by \(3\ell\), hence vanishes. The cycle \([\Spec k_\ell]-\tfrac{\ell-1}2[\Spec k_2]\) has degree one.

Regard \(\Gamma_H\) as a \(\Q\)-scheme mapping to \(t\), \(z\) and \(Q_{t,H}\), embed it and the neutral marks in \(X\), and cut as before. Over completions above \(S\) inside those of \(K\), no geometric component of any \(\Gamma_H\) is fixed by Galois, so the exact local control of \cite[Part III]{thr}, \cite{towertest} applies to this mixed locus and \(Y_t(F)\) consists of the marks in \(F\). The local and obstruction arguments are unchanged. For survival, lift \(\Gamma_H\) to the pointed component over \(u''\); each chosen local mark is rationally equivalent there to the base change of the degree-one cycle, so all Brauer classes evaluate as constants \cite[Part IV]{thr}.
\end{proof}

\subsection{Two remarks}

\begin{remark}[Relation to earlier constructions]
Excluding exactly the subfields of a given field by a product of restrictions of scalars \(\prod\Res_{E/\Q}X_E\) is the device of Li \cite[\S{}7]{li}, whose \(X_E\) has an empty Brauer--Manin set over \(E\) only. Granting that preprint, its varieties could replace our tests inside the same host, the positive points \(Q_{t,H}\) being supplied by their rational points over proper extensions of \(E\). The tests above are elementary by comparison: one conic bundle, interpolation, and the reciprocity law for quaternion algebras. For prescribed local images of several classes on a conic bundle see \cite{berg}; dependence of Châtelet arithmetic on the base field is studied in \cite{wu}.
\end{remark}

\begin{remark}[Larger towers]
Let \(L\supseteq K\) be a pro-odd Galois extension and run the construction with exact local control for all its completions. Survival still holds over every finite \(M\subset L\) whose image \(D_M\) in \(G\) lies in \(\cR_t\). The obstruction need not: a slot \(F_O\) with \(F_O\cap K=E\) may have a completion containing part of the completion of \(K\), which makes the corresponding place flexible. This is the phenomenon of \cite[\S{}1]{wild}. The next subsection describes what a variant does compute on all layers.
\end{remark}

\subsection{Disjunctions over an infinite tower}\label{sec:tower}

Let \(L/\Q\) now be Galois, possibly infinite, with all finite subextensions of odd degree, and assume \(B(M)=B(\Q)=T\) for every finite \(M\subset L\), \(n\ge3\). As just noted, the tests of this section do not compute \(D_M\in\cR_t\) on all layers. Read on their own terms, however, they compute something the local stage cannot.

Fix distinct odd primes \(v_1,\dots,v_r\), for each \(i\) a finite Galois extension \(P_i/\Q_{v_i}\) with group \(\Gamma_i\), and a family \(\cA_i\) of subgroups of \(\Gamma_i\). For finite \(M\subset L\) put
\[
e_i(M)=1\iff \operatorname{im}(G_{M_w}\to\Gamma_i)\in\cA_i\ \text{for \emph{some} place }w\mid v_i\text{ of }M,
\]
and \(e_i(M)=0\) otherwise. Each \(e_i\) is nondecreasing in \(M\).

\begin{theorem}\label{thm:tower}
For each \(t\in T\) let \(\Phi_t:\{0,1\}^r\to\{0,1\}\) be nondecreasing. There is \(Y\to B\) with the geometric properties of Theorem~\ref{thm:brauer} such that for every finite \(M\subset L\) and every pointed cover \((B',u)\) over \(t\), the fibre \(Y'_u\) has no \(M\)-point, has points over every completion of \(M\), and admits an adelic lift in \(Y'(\A_M)^{\et,\Br}\) (equivalently in \(Y'(\A_M)^{\Br}\)) if and only if \(\Phi_t(e_1(M),\dots,e_r(M))=1\).
\end{theorem}

By contrast, over a single base point the local stage expresses only conditions of the form ``for every \(i\) in a given set, \emph{every} place above \(v_i\) satisfies a local requirement''; disjunctions cost extra base points \cite[\S\S3, 4A]{wild}. Here one base point carries an arbitrary monotone combination, at the price of the existential quantifier inside each \(e_i\).

\begin{lemma}\label{lem:chatelet}
Let \(\Sigma_0\) be a finite nonempty set of odd primes. There is a Châtelet surface \(V/\Q\), \(y^2-az^2=f(x)g(x)\), with \(\alpha=(a,f)\) and \(o\in V(\Q)\), \(\alpha(o)=0\), such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item for every number field \(M\) of odd degree, \(\Br(V_M)=\Br(M)+\langle\alpha\rangle\);
\item \(\alpha\) vanishes at all local points outside \(\Sigma_0\cup\{a\}\), over every finite extension;
\item for \(v\in\Sigma_0\) and \(x_0\in\Q_v\) in a suitable nonempty open set, \(v(f(x_0))=v(g(x_0))=1\), so that \((a,f(x_0))\ne0=(a,f(x_0)g(x_0))\).
\end{enumerate}
\end{lemma}
\begin{proof}
Put \(N=\prod_{v\in\Sigma_0}v\), \(f=x^2-d\), \(g=x^2-d+N^2\). Choose odd primes \(\ell_1\ne\ell_2\), larger than \(5\) and prime to \(N\), and \(d\equiv1\pmod N\) with \(d\) a nonsquare modulo \(\ell_1\) and \(d-N^2\) a nonsquare modulo \(\ell_2\), both units there. By Dirichlet choose a prime \(a\equiv1\pmod8\), \(a\nmid N\ell_1\ell_2\), which is a nonsquare modulo each \(v\in\Sigma_0\) and a square modulo \(\ell_1,\ell_2\). Then \(f,g\) are distinct and irreducible over \(M(\sqrt a)\) for \([M:\Q]\) odd, which gives (a) by \cite[Theorem 6.5(e)]{berg}. Part (b) is Lemma~\ref{lem:support}, using \(g-f=N^2\). For (c) take \(x_0=\rho+v\) with \(\rho\in\Z_v\), \(\rho^2=d\).
\end{proof}

\begin{lemma}\label{lem:auxpt}
In Lemma~\ref{lem:chatelet} let \(S\supseteq\Sigma_0\cup\{a\}\) be a finite set of primes, \(F_1\) a number field and \(w_0\mid v\in\Sigma_0\) a place of \(F_1\). There are a quadratic extension \(L'/F_1\) and \(y\in V(L')\) such that, among places above \(S\), \(L'/F_1\) splits only at \(w_0\), and \(\alpha(y)\) has bit \(1\) at both places above \(w_0\).
\end{lemma}
\begin{proof}
Approximate \(x_0\) at \(w_0\) by \(x\in F_1\); if \(F_{1,w_0}/\Q_v\) is ramified replace \(v\) by a uniformizer in (c), the same computation applying in \(F_{1,w_0}\). Choose \(L'=F_1(\sqrt s)\) split at \(w_0\) and nonsplit at every other place above \(S\) and at every place where \((a,f(x)g(x))\) ramifies. The latter avoids \(w_0\), so the conic over \(x\) has an \(L'\)-point \(y\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tower}]
Write each \(\Phi_t=\bigwedge_k\bigvee_{i\in I_k}e_i\). The constant \(1\) is the empty conjunction and the constant \(0\) is handled by one clause whose index set consists of a fresh odd prime with empty family. Attach to each clause \(k\) its own surface \(V_k\) from Lemma~\ref{lem:chatelet} with \(\Sigma_0=\{v_i:i\in I_k\}\), and bits \(\eps_{k,i}\) summing to \(1\). Let \(S\) contain all \(v_i\) and all supports.

For each maximal \(\Lambda\in\cA_i\) fix a number field \(F_\Lambda\) with \(F_\Lambda\otimes\Q_{v_i}\cong P_i^\Lambda\), by approximating a defining polynomial; then \(F_\Lambda\) embeds in \(M_w\) exactly when the image of \(G_{M_w}\) lies in a conjugate of \(\Lambda\). The finite étale \(\Q\)-scheme \(A_k\to V_k\) consists of: for each \(i\in I_k\), a mark over \(\Q\) carrying \(\eps_{k,i}\) at \(v_i\); for each such \(\Lambda\), a mark over \(F_\Lambda\) carrying \(1-\eps_{k,i}\) at its place above \(v_i\); for each remaining \(v\in S\), a mark over \(\Q\) carrying \(0\); and a covering family carrying \(0\). Marks with bit \(1\) come from Lemma~\ref{lem:auxpt}, marks with bit \(0\) from selective or covering quadratic extensions sent to \(o\). Thus over \(M_w\), \(w\mid v_i\), \(i\in I_k\), the available bits are \(\{\eps_{k,i}\}\), enlarged to \(\{0,1\}\) exactly when \(w\) witnesses \(e_i(M)=1\); elsewhere only \(0\) occurs.

The marks over \(t\) form \(\prod_kA_k\), taken over the clauses of \(\Phi_t\), times a free triple so that there are no points over \(L\); unused factors of \(W=\prod_kV_k\) receive \(o\). Build \(Y\) with exact local control above \(S\) for all completions in \(L\).

Fix \(M\). For clause \(k\), if no \(e_i(M)\) with \(i\in I_k\) equals \(1\), each \(v_i\) contributes an odd number of copies of \(\eps_{k,i}\) (the local degrees above \(v_i\) are odd and sum to the odd degree \([M:\Q]\)) and the total for \(\alpha_k\) is \(\tfrac12\). If \(\Phi_t(e(M))=1\), choose in each factor \(A_k\) local marks of even total. To see that the resulting tuple survives on \(Y\times_BB''\), lift an ambient class \(\beta\) as before and restrict it to \(\{(u'',z)\}\times W_M\times\PP^{N_0}\), where it is pulled back from \(W_M\). As \(W\) is geometrically rational with a rational point, \(\Br(W_M)/\Br(M)\cong H^1(M,\Pic\overline W)=\bigoplus_kH^1(M,\Pic\overline V_k)\), so by Lemma~\ref{lem:chatelet}(a) the restriction is a constant plus a sum of pulled-back \(\alpha_k\).
\end{proof}

\begin{example}
In the tower of \cite{p3} take two primes \(v_1,v_2\) outside the permitted ramification set, \(P_i\) the unramified quintic extension and \(\cA_i=\{1\}\). Then \(e_i(M)=1\) exactly when some completion of \(M\) above \(v_i\) is nontrivial. Let \(\Phi=e_1\vee e_2\). No local threshold over a single base point induces the same predicate on all layers: a real failure over \(\Q\) persists everywhere in \(L\), and if it failed at a prime \(v\), a cyclic layer nontrivial above one \(v_i\ne v\) and split completely at \(v\) and at the other \(v_j\) \cite[\S{}2]{wild} would satisfy \(\Phi\) and fail locally.
\end{example}

\section{Separating the two Brauer--Manin tests}\label{sec:stages}

In \cite{thr} and in Theorem~\ref{thm:brauer} the ordinary and the étale Brauer--Manin sets become nonempty at the same layer. This is forced by the shape of the ambient variety. Twisting that variety along one double cover of the base separates the two thresholds. Details for this section and the next are in the accompanying note \repo{notes/stages.md}.

\subsection{Product ambients cannot separate them}

\begin{proposition}\label{prop:nosep}
Let \(B,W\) be smooth projective geometrically integral over a number field, \(\pi_1(\overline W)=1\), and let \(Y\subset B\times W\) be cut out by successive smooth ample hypersurface sections, \(\dim Y\ge3\). For a finite extension \(M\) and \(t\in B(M)\), every adelic point of \(Y_M\) over \(t\) (over its component at real places) lying in \(Y(\A_M)^{\Br}\) lies in \(Y(\A_M)^{\et,\Br}\).
\end{proposition}
\begin{proof}
Every finite torsor on \(Y_M\) comes from \(B_M\). Twist it by its fibre at \(t\) and let \(B''\) be the component through the resulting rational lift \(u\). Lift the tuple to \(Y''=Y\times_BB''\) over \(u\), at real places by lifting a path from \(t\). A class on \(Y''\) is the restriction of some \(\alpha\in\Br(B''\times W_M)\) \cite[Part IV]{thr}. Put \(\alpha_u=\alpha|_{\{u\}\times W_M}\). The difference \(\alpha-\mathrm{pr}_W^*\alpha_u\) vanishes on \(\{u\}\times W_M\), hence also along the real component of \(u\) in each \(B''\times\{w\}\). So \(\alpha\) takes the same values on the lifted tuple as \(\mathrm{pr}_W^*\alpha_u\) takes on the original one, and the latter class is defined on \(Y_M\).
\end{proof}

This covers classes obtained by corestriction from further covers. Covers without a rational lift over \(t\) impose nothing, since for each torsor one may choose the twist above. The same argument applies to a general smooth fibration \(X\to B\) with the same fundamental group, for tuples over \(t\), whenever no pointed cover \((B',u)\) enlarges the image of \(\Br(X\times_BB')\) in \(\Br(X_t)\). Poonen's threefold \cite[Theorems 8.2, 9.1]{poonen} is an instance.

\subsection{A twisted ambient}

\begin{theorem}\label{thm:four}
Let \(n\ge3\), let \(C\) be the genus-seven curve of \cite[Part V]{thr} with its single point, \(B=C^n\), \(t\in B(\Q)\), and let \(\Q_j\) be the layer of degree \(5^j\) of the cyclotomic \(\Z_5\)-extension. For all integers \(0\le a\le c\le d\le b\) there is \(Y\to B\) with the geometric properties of Theorem~\ref{thm:brauer} such that for every \(j\ge0\):
\begin{center}\small\upshape
\begin{tabular}{@{}lccccc@{}}
\toprule
layer & Selmer sections & finite descent & \(\Br\) & \(\et,\Br\) & \(\#Y(\Q_j)\)\\
\midrule
\(j<a\) & 0 & empty & empty & empty & 0\\
\(a\le j<c\) & 1 & nonempty & empty & empty & 0\\
\(c\le j<d\) & 1 & nonempty & nonempty & empty & 0\\
\(d\le j<b\) & 1 & nonempty & nonempty & nonempty & 0\\
\(b\le j\) & 1 & nonempty & nonempty & nonempty & \(5^b\)\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\paragraph{Ingredients.} The curve \(C\) maps with degree three to \(H:y^2=x^3+4x\), sending its rational point to \(O\). Pulling back the \(2\)-isogeny from \(y^2=x^3-16x\), \((x,y)\mapsto\bigl(\tfrac{x^2-16}{4x},\tfrac{y(x^2+16)}{8x^2}\bigr)\), gives a connected étale double cover \(\widetilde C\to C\). Let \(\widetilde B=\widetilde C\times C^{n-1}\), with involution \(\iota\) and a rational point \(u\) over \(t\). Let \(V\) be the Châtelet surface \(y^2+31z^2=(1-x^2)(1+x^2)\) of \cite[Part II]{thr} with \(\alpha=(-31,1-x^2)\), \(P_0=(0,1,0)\in V(\Q)\) and \(P_1=(1/4,\sqrt{14}/4,1/16)\). In the tower \(\alpha\) vanishes away from \(31\); at \(31\) it has invariant \(0\) at \(P_0\) and \(\tfrac12\) at both conjugates of \(P_1\).

Let \(\tau\) act on \(\widetilde B\times V\times V\) by \(\iota\) and by swapping the two copies of \(V\), and put \(X_0=(\widetilde B\times V\times V)/\langle\tau\rangle=\Res_{\widetilde B/B}V_{\widetilde B}\). Write \([u,w]\) for the image of \((u,w)\). The ambient variety is \(X=X_0\times V_0\times Z\times\PP^{N_0}\), where \(V_0\) is a third copy of \(V\) carrying \(\alpha_0\).

\begin{lemma}\label{lem:sym}
Let \(M\) be a number field, \(\beta\in\Br(X_M)\), \(F\supseteq M\) a field and \(P\in V(F)\). Then \(\beta\) takes the same value at \(([u,(P,P)],P_0,z,o)\) and at \(([u,(P_0,P_0)],P_0,z,o')\) for all \(o,o'\in\PP^{N_0}(F)\).
\end{lemma}
\begin{proof}
Pull back to the double cover and restrict to the slice through \((P_0,z)\in V_0\times Z\), obtaining a \(\tau\)-invariant \(\gamma\in\Br(\widetilde B_M\times V\times V)\). Because \(\overline V\) is rational, the geometric Picard group of this product is the sum of those of the factors and its geometric Brauer group is that of \(\widetilde B\) \cite{cts}. Subtracting from \(\gamma\) the pullbacks of its restrictions to the three slices through \((u,P_0,P_0)\) therefore leaves a class in the algebraic Brauer group whose image in \(H^1(M,\Pic)\) vanishes, so \(\gamma=\gamma_B+\gamma_1+\gamma_2\) with \(\gamma_i\in\Br(V_M)\), \(\gamma_i(P_0)=0\). Invariance under \(\tau\) gives \(\gamma_1=\gamma_2\). Finally \(V\) is rational over \(\Q(\sqrt{-31})\), so \(2\gamma_1(P)=0\).
\end{proof}

\paragraph{Assembly.} The lemmas of \cite[Part III]{thr} are stated for a product \(B\times W\). Their proofs use jet counts on the ambient variety, the fact that all fibres over \(B\) are smooth of the same dimension, and sections of an ideal sheaf on the marked fibre, so they apply to \(X\to B\) with any very ample bundle. Comparing \(\pi_1\) of the double covers gives \(\pi_1(\overline X)\cong\pi_1(\overline B)\).

Use three positions in the fibre over \(t\), given by their coordinates in \((V_0,X_0)\): \emph{bad} \((P_1,[u,(P_1,P_1)])\), \emph{middle} \((P_0,[u,(P_1,P_1)])\) and \emph{good} \((P_0,[u,(P_0,P_0)])\). With \(A_2=\Spec\Q(\sqrt{14})\) and \(A_3\) the cubic of \cite[Part II]{thr}, which has no points above \(31\), place \(\Spec\Q_a\times A_2\) at bad, \(\Spec\Q_c\times A_2\) at middle, and \(\Spec\Q_d\times A_2\), \(\Spec\Q_b\) and \(A_3\) at good. Cut so that above \(31\) the local points over \(t\) are exactly these marks.

\begin{proof}[Proof of Theorem~\ref{thm:four}]
Points, Selmer sections and finite descent are as in \cite{thr}, and every survivor of either Brauer test is an adelic lift of \(t\). For \(j<c\) only bad marks are available at \(31\) and \(\alpha_0\) obstructs. For \(j\ge c\) choose middle or good marks everywhere; by Lemma~\ref{lem:sym} every class on \(X_{\Q_j}\) evaluates as at one rational point of \(X\).

For \(j<d\) consider the torsor \(\widetilde Y=Y\times_B\widetilde B\). A nontrivial quadratic twist has no lift over \(t\) at some finite place. On \(\widetilde Y\) itself pull back \(\alpha\) from the first factor \(V\). Both lifts of a bad or middle mark have \(P_1\) in that factor, so every lift of the tuple is obstructed, whichever sheets are used. For \(j\ge d\) choose good marks; on the pointed component of any twisted torsor they vary only inside one projective space, as in Section~\ref{sec:assembly}.
\end{proof}

The note proves the same for three nested families of subgroups in the setting of \cite[Theorem B]{thr}. The construction uses only the published inputs of \cite[Theorem A]{thr}. It is confined to dimension at least three, where all Brauer classes on covers come from the ambient variety. Separations of the two sets go back to Skorobogatov's bielliptic surface \cite{skor}, also a free quotient by an involution; see \cite{bbmpv} for Enriques surfaces and \cite{wu2} for the effect of extending the ground field on Châtelet pencils.

\section{Prescribing the index}\label{sec:index}

For a noncyclic \(5\)-group \(G\), \cite[Theorem 6]{p3} constructs two finite \(G\)-sets \(C_\pm\) that become isomorphic on every proper subgroup, although \(C_+\) has five fixed points and \(C_-\) none. Section 8 there observes that the corresponding finite point schemes have indices \(1\) and \(5\), and that this says nothing about the index of a whole variety carrying them. Here the index \(\operatorname{ind}(X)\), the positive generator of \(\deg Z_0(X)\), is prescribed over all subfields of a finite Galois extension.

\subsection{An input with constant evaluation}

\begin{theorem}\label{thm:gadget}
Let \(k\) be a number field and \(m\ge2\). There are a smooth affine \(k\)-variety \(U\), rational over a cyclic extension of degree \(m\), a class \(\beta\in\Br(U)[m]\) extending to any smooth projective compactification \(\cG_m(k)\), a finite place \(\mathfrak p\) and a generator \(\lambda\) of \(\tfrac1m\Z/\Z\) such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item for every finite extension \(F/k_v\), \(U(F)\ne\varnothing\) and \(\inv_F\beta\) equals \([F:k_{\mathfrak p}]\lambda\) on all of \(\cG_m(k)(F)\) if \(v=\mathfrak p\), and \(0\) otherwise;
\item for every finite \(L/k\), \(\cG_m(k)(L)\ne\varnothing\) if and only if \(m\mid[L:k]\). Hence \(\operatorname{ind}\cG_m(k)_L=m/\gcd(m,[L:k])\).
\end{enumerate}
\end{theorem}

This is the case of a singleton in Li's theorem \cite[Theorem 1.4, Corollary 8.1]{li2}. We borrow his test by characteristic polynomials and give a short self-contained construction with an algebraic class, so that nothing below depends on that preprint.

\begin{proof}[Construction and outline]
Let \(E=kE_0\), where \(E_0\) is cyclic of degree \(m\) inside the real subfield of \(\Q(\zeta_q)\) for a prime \(q\equiv1\bmod 2m\) unramified in \(k\). For \(b\in\mathbb G_m\) let \(\cA_b\) be the cyclic algebra attached to \(E/k\) and \(b\), with class \((\chi,b)\). Let \(P\) be the minimal polynomial of an integral generator of \(E/k\) and \(f_s=P-sT^{m-1}\). For a central simple algebra \(A\) of degree \(m\) over \(F\supseteq k\) let \(R(A)\) be the set of \(s\in F\) for which \(f_s\) is separable and is the reduced characteristic polynomial of an element of \(A\). This holds exactly when every factor of \(F[T]/(f_s)\) splits \(A\) \cite[Proposition 2.6]{prap}.

Three properties of \(R(A)\) matter. If \(A\) is split, \(R(A)\) is cofinite. If \(F\) is complete for a discrete valuation, the integers of \(k\) are integral in \(F\) and \(A\) is not split, then \(R(A)\) consists of integral elements, because for \(v(s)<0\) the rescaled polynomial reduces to \(W^{m-1}(W-1)\) and acquires a simple root \cite[Lemma 3.1]{li2}. If \(F/k_v\) is finite and \(v(s)\) exceeds \(m\) times the largest valuation of a difference of roots of \(P\), then \(f_s\) defines \(E\otimes F\), so \(s\in R(\cA_b)\) for all \(b\).

Choose \(\mathfrak p\) inert in \(E/k\), \(c\in k^\times\) with \(v_{\mathfrak p}(c)=1\), \(\lambda=\inv_{\mathfrak p}(\chi,c)\), and let \(S_0\) be the set of places where \((\chi,c)\) ramifies. Choose integers \(\omega,\kappa\) of \(k\) generating a power of \(\mathfrak p\) and a sufficiently high power of \(\prod_{S_0}v\). Let \(S\) consist of the places other than \(\mathfrak p\) in \(S_0\), ramified in \(E/k\) or in the support of \(c\). Choose \(\rho\) integral at \(\mathfrak p\) with \(v(\rho)<-v(\kappa)\) on \(S\), and \(\mu\) with \(v_{\mathfrak p}(\mu)<-v_{\mathfrak p}(\kappa)\), integral on \(S_0\setminus\{\mathfrak p\}\). Writing \(x\in\cT(A)\) for \(x=(s'-s)/\kappa\) with \(s,s'\in R(A)\), let \(U\) parametrize \(b\in\mathbb G_m\) together with witnesses for
\[
b+\omega/b\in\cT(\cA_b),\qquad \rho\in\cT(\cA_b),\qquad \mu\in\cT(\cA_{b/c}),
\]
and put \(\beta=(\chi,b)\). Over \(E\) the algebras are matrix algebras, the characteristic polynomial map is smooth over separable polynomials, and its fibres are rational, so \(U\) is smooth, geometrically integral of dimension \(4+6m(m-1)\) and \(E\)-rational.

At a divisorial valuation of \(k(U)\) all constants are units, so the first condition forces \(v(b)=0\) whenever \(\beta\ne0\), and \(\beta\) extends by purity \cite{cts}. Over \(F/k_{\mathfrak p}\) the third condition forces \((\chi,b)=(\chi,c)\); over \(S\) the second forces \((\chi,b)=0\); elsewhere the first does, since units are norms in unramified extensions. The choices \(b=c\) and \(b=1\) give local points. Summing over the places of \(L\) above \(\mathfrak p\), a zero-cycle \(z\) on \(\cG_m(k)_L\) pairs with \(\beta\) to \([L:k]\deg(z)\lambda\), which must vanish.

Conversely, if \(m\mid[L:k]\) there is a global class \((\chi,b)\) over \(L\) agreeing with \((\chi,c)\) above \(\mathfrak p\) and split elsewhere. Adjusting \(b\) by a norm makes \(v(b)=v(c)\) where it ramifies. Choosing each \(s\) in \(\kappa\cO_w\) at the places where the relevant algebra ramifies, the polynomials embed locally, hence globally \cite[Proposition 2.7]{prap}.
\end{proof}

For \(k=\Q\) and \(m=5\) one may take \(E=\Q(\zeta_{11})^+\), \(\mathfrak p=7\), \(c=\omega=7\), \(\kappa=7\cdot11^2\), \(\rho=11^{-3}\), \(\mu=7^{-2}\).

\subsection{All admissible patterns}

\begin{theorem}\label{thm:index}
Let \(K/\Q\) be finite Galois and \(I\) a function from the subfields of \(K\) to the positive integers. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some nonempty \(\Q\)-scheme \(X\) of finite type has \(\operatorname{ind}(X_M)=I(M)\) for all \(M\subseteq K\).
\item \(I\) is \(\Gal(K/\Q)\)-invariant and \(I(M')\mid I(M)\mid[M':M]\,I(M')\) whenever \(M\subseteq M'\).
\item For every \(n\ge2\) and every product \(B/\Q\) of \(n\) smooth projective geometrically connected curves with \(B(\Q)\ne\varnothing\), there is a smooth projective geometrically integral \(n\)-fold \(Y\) with ample cotangent bundle and a finite flat map \(Y\to B\) inducing an isomorphism of arithmetic fundamental groups, such that \(Y(\A_\Q)\ne\varnothing\) and \(\operatorname{ind}(Y_M)=I(M)\) for all \(M\subseteq K\).
\end{enumerate}
\end{theorem}
\begin{proof}[Outline]
(i)\(\Rightarrow\)(ii) is pullback and pushforward of zero-cycles. For the converse let \(\cG_1(k)=\Spec k\) and, for a finite product \(\cV=\prod_j\Res_{F_j/\Q}\cG_{m_j}(F_j)\),
\[
J(M)=\operatorname*{lcm}_{j,N}\ \frac{m_j}{\gcd(m_j,[N:F_j])},
\]
with \(N\) running over the factors of \(F_j\otimes_\Q M\). Then \(\cV(M)\ne\varnothing\) exactly when \(J(M)=1\); \(J(M)\) divides \(\operatorname{ind}(\cV_M)\), by summing the divisibilities \(m_j\mid[N':F_j]\) over the factors \(N'\) of \(N\otimes_MM'\) for a closed point of residue field \(M'\); and \(\cV(M')\ne\varnothing\) whenever \(J(M)\mid[M':M]\) and \(M'/M\) is linearly disjoint from all \(N\).

Take the factors \((F,\ell^{v_\ell(I(F))})\) for all \(F\subseteq K\) and primes \(\ell\mid I(\Q)\). The term \(F=N=M\) gives \(I(M)\mid J(M)\), and for \(N\cong F\cdot gM\) condition (ii) gives \(I(F)\mid[N:F]\,I(N)\mid[N:F]\,I(M)\), so \(J(M)=I(M)\).

Apply the geometric lemma of \cite{geocuts} in \(B\times Z\times\cV\times\PP^{N_0}\), marking over one \(t\in B(\Q)\) a point with residue field \(MA_M\) for each \(M\), where \(A_M/\Q\) is cyclic of degree \(I(M)\) and disjoint from \(K\), and the components of an everywhere locally soluble union of abelian fields of degree \(I(\Q)\). The latter is a product, over the prime factors \(\ell\) of \(I(\Q)\), of the unions of all degree-\(\ell\) subfields of a real \((\Z/\ell)^3\)-extension with three distinct prime conductors, whose decomposition groups have rank at most two. The map \(Y\to\cV\) bounds \(\operatorname{ind}(Y_M)\) from below and the marks bound it from above.
\end{proof}

For example, in a \(C_5^2\)-extension the single factor \(\Res_{F_1/\Q}\cG_5(F_1)\) gives index \(5\) over \(\Q\) and \(F_1\) and index \(1\) elsewhere. Products of restrictions of scalars are used in the same way for solubility in \cite[\S{}7]{li}.

\begin{corollary}\label{cor:indextower}
A sequence \(I_j=\operatorname{ind}(X_{\Q_j})\) necessarily has the form \(m5^{e_j}\) with \(m\) fixed and prime to \(5\) and \(e_j-e_{j+1}\in\{0,1\}\). Every such sequence with \(e_j=0\) for large \(j\) is realized at all \(j\) by one \(Y\) as in Theorem~\ref{thm:index}\textup{(iii)}.
\end{corollary}
\begin{proof}
Use \(\cG_m(\Q)\times\prod_{e_s>0}\Res_{\Q_s/\Q}\cG_{5^{e_s}}(\Q_s)\) and marks of degree \(I_i\) over \(\Q_i\), for \(i\) up to the first layer with \(e_i=0\).
\end{proof}

\begin{corollary}\label{cor:hidden}
Let \(K/\Q\) be a locally cyclic extension with noncyclic \(5\)-group \(G\) and \(B(K)=\{t\}\), as in \cite[Theorem 6]{p3}. For varieties over \(B\) with the point sets \(C_\pm\) of that theorem, \((\operatorname{ind}Y_+,\operatorname{ind}Y_-)\in\{(1,1),(1,5)\}\), and both indices are \(1\) over every \(M\ne\Q\) in \(K\). The pair \((1,5)\) occurs in every dimension \(n\ge2\), with the same point counts and fundamental group and with the section of \(t\) locally induced everywhere on both.
\end{corollary}
\begin{proof}
The orbits of \(C_-\) have size divisible by \(5\) and some have size \(5\). Build \(Y_-\) with \(\cV=\cG_5(\Q)\) and with exactly the points of \(C_-\) as marks; these suffice for local solubility because decomposition groups are proper. Residual points over \(t\) are kept out of \(K\) by full symmetric monodromy, as in \cite[\S{}3]{p3} and \cite{localbrauer}.
\end{proof}

An unconditional instance is the compositum of the quintic fields of conductors \(11\) and \(241\). Unlike in \cite[Theorem 6]{p3}, here \(Y_-(\A_\Q)^{\Br}=\varnothing\). The same happens in all our examples whenever the index exceeds \(1\), as conjecture (E1) on zero-cycles \cite{cts} predicts.

\begin{remark}[Persistent indices]\label{rem:persist}
If \(X(\A_k)\ne\varnothing\) and a subgroup of \(\Br(X)\) killed by \(e\) is restricted to \(X_M\), the family of local zero-cycles \(\tfrac{e}{\gcd(e,[M:k])}[x_w]\) pulled back from an adelic point of \(X\) is orthogonal to it. So classes of bounded order from one fixed layer cannot keep \(5\mid\operatorname{ind}(X_{\Q_j})\) for all \(j\). Whether some smooth projective \(X\) with \(X(\A_\Q)\ne\varnothing\) has this property is left open.
\end{remark}

\section{Relative correspondences on finite flat surfaces}\label{sec:flat}

The question left open in \cite[Part VI]{thr} asks for one surface \(Y\), finite flat directly over a product \(B=C_1\times C_2\) of hyperbolic curves and with the same fundamental group, on which differences of points in a fixed fibre are invisible to the Brauer pairing after every pointed étale base change. A mechanism surviving all base changes would most naturally be pulled back from \(B\): an automorphism of \(Y\) over \(B\) acting trivially on holomorphic \(2\)-forms or on \(\CH_0\), in the manner of symplectic automorphisms \cite{voisin12}, or an averaging operator. The following excludes every mechanism of that shape. Details are in the accompanying note \repo{notes/flat.md}.

Let \(f:Y\to B=C_1\times C_2\) be finite of degree \(d\) from a smooth projective connected complex surface, \(g_i=g(C_i)\ge2\), with connected fibres of \(\varphi=\mathrm{pr}_1f\); this is automatic if \(b_1(Y)=b_1(B)\). Let \(\cA\) be the algebra spanned by the components of \(Y\times_BY\) dominating \(B\). If \(S\) is a geometric generic fibre with monodromy group \(G\), then \(\cA\cong\End_{\Q[G]}\Q[S]\), a semisimple algebra containing \(\Q[\operatorname{Aut}(Y/B)]\) and \(f^*f_*\). Write \(\operatorname{rk}\theta\) for the rank on \(\Q[S]\).

\begin{theorem}\label{thm:flat}
For every \(\theta\in\cA\),
\[
\dim\theta\,H^0(Y,\Omega^2_Y)\ \ge\ \operatorname{rk}(\theta)\,(g_1-1)(g_2-1).
\]
\end{theorem}
\begin{proof}
The operators act on the bundle \(f_*\Omega^2_Y\) by pullback and trace along normalizations of the components; traces of regular top forms under finite maps of smooth surfaces are regular in codimension one. By semisimplicity we may take \(\theta=e\) idempotent of rank \(r\). Let \(\cV=\varphi_*\omega_{Y/C_1}\) and let \(F=\varphi^{-1}(c)\) be a general fibre, \(g:F\to C_2\). Then \(g_*\Q_F\) is the intermediate extension of the local system with fibre \(\Q[S]\), and for \(P=e\,g_*\Q_F\) the Euler--Poincaré formula gives
\[
\dim eH^1(F,\Q)\ \ge\ -\chi(C_2,P)\ \ge\ 2r(g_2-1).
\]
Hodge symmetry yields \(\operatorname{rank}e\cV=\dim eH^0(F,\Omega^1_F)\ge r(g_2-1)\). By Fujita \cite{fujita} \(\cV\) is nef, hence so is its summand \(e\cV\), and Riemann--Roch on \(C_1\) gives \(h^0(C_1,e\cV\otimes\omega_{C_1})\ge\operatorname{rank}(e\cV)(g_1-1)\).
\end{proof}

\begin{corollary}\label{cor:flat}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(p_g(Y)-p_g(B)\ge(d-1)(g_1-1)(g_2-1)\), and no nonidentity automorphism of \(Y\) over \(B\) acts trivially on \(H^0(Y,\Omega^2_Y)\).
\item If \(f\) is an isomorphism on étale fundamental groups and \(B'\to B\) is a product of connected étale covers, the pullback of \(\theta\) has rank at least \(2\operatorname{rk}(\theta)[B':B](g_1-1)(g_2-1)\) on \(H^2(Y\times_BB',\Q)/\mathrm{NS}_\Q\), that is, on the rational geometric Brauer group.
\item If \(\theta_*[y]=0\) in \(\CH_0(Y)_\Q\) for general \(y\), then \(\theta=0\). In particular \(f_*\) is not injective on \(\CH_0\otimes\Q\) when \(d\ge2\).
\item For \(b\in B(\C)\) outside a countable union of curves, the \(d\) points of \(f^{-1}(b)\) are linearly independent in \(\CH_0(Y)\), and likewise in every connected étale pullback over the same \(b\).
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Take \(e=1-\frac1df^*f_*\). (b) Add the \((2,0)\) and \((0,2)\) parts and use multiplicativity of \((g_1-1)(g_2-1)\). (c) By decomposition of the diagonal \cite{bs} the correspondence underlying \(\theta\) is supported on \(D\times Y\) for a curve \(D\), so its transpose kills \(H^0(Y,\Omega^2)\). (d) The generic kernel \(N\subseteq\Q[S]\) of \(n\mapsto\sum n_s[y_s]\) is \(G\)-stable, hence equals \(e\,\Q[S]\) for an idempotent \(e\in\cA\) to which (c) applies.
\end{proof}

\begin{remark}
This is a statement about generic fibres over \(\C\). It says nothing about one prescribed fibre over \(\Qbar\), where differences in a fibre lie in the Albanese kernel and are expected to vanish in \(\CH_0\otimes\Q\) by Beilinson's conjecture, nor about whether the classes actually defined over a fixed number field detect those differences. The original problem stays open. A simpler observation in the same note rules out importing relations through a correspondence \(\Gamma\to V\), \(\Gamma\to Y\) over \(B\), flat over an auxiliary \(V\to B\): on a connected subset of \(V_t\) the induced cycle in \(f^{-1}(t)\) is constant.
\end{remark}

\section{What remains open}\label{sec:outlook}

\begin{enumerate}
\item \textbf{Exact densities.} Abundance gives a positive lower density and bounded gaps on the logarithmic scale. Serre's conjecture predicts density one after a finite extension. Nothing here bounds the non-ordinary primes from above.
\item \textbf{Effectivity inside one framework.} Hypothesis~\ref{hyp:E} is the only input of Section~\ref{sec:ordinary} from outside the ATC series. By Section~\ref{sec:free}, a proof internal to that series must see more than integrality of extremal slopes; a natural test case, already singled out in \cite{wb}, is a representation with labels \(0,4\).
\item \textbf{\(\mu\)-ordinarity off the identity component.} Proposition~\ref{prop:blind} shows that witnesses cannot be forced into a prescribed non-identity class by the present method.
\item \textbf{Frequencies in simple factors.} By Theorem~\ref{thm:convC} the passage from algebraic Satake eigenvalues to vanishing frequencies is reduced to adjoint parameters of simple groups. The basic open case is a Maass form on \(\GL_2\).
\item \textbf{Strict probes.} Is the strict test one step below maximal coniveau exact for a fixed elliptic curve on every variety? Theorem~\ref{thm:exact} settles the meaning of this question only for the trace test.
\item \textbf{Pole costs.} The least \(s_2\) over unrestricted approximants of the jets in Section~\ref{sec:poles} is only known to lie between \(N\) and \(\tfrac43N\). More important is the minimum over all jets lifting one seed, which Theorem~\ref{thm:slope} settles only inside a fixed algebra.
\item \textbf{Infinite towers.} Theorem~\ref{thm:tower} realizes one class of Brauer predicates on all layers of an infinite tower. A classification comparable to the one known for the local stage \cite{design}, combining global and local data and allowing rational points, is missing.
\item \textbf{Further stages and indices.} Theorem~\ref{thm:four} needs dimension at least three and a unique place above \(31\). We do not know whether the index can stay divisible by \(5\) along the whole cyclotomic tower.
\item \textbf{Finite flat surfaces.} The problem of \cite[Part VI]{thr} is untouched in its positive direction. After Section~\ref{sec:flat}, a solution should probably exploit either the special fibre over \(t\) or genuinely arithmetic constraints on the classes defined over the ground field.
\end{enumerate}

\section{Formalization and provenance}\label{sec:formal}

\subsection{What has been checked in Lean}

The \href{\repourl/tree/main/lean}{accompanying repository} contains a development in Lean~4 over Mathlib. It reuses modules of the Tau Ceti library \cite{tauceti} for majorization, the dominance order on coweights, Stembridge's lemma and the statement of Schanuel's conjecture. Mathlib has no geometric Galois representations, automorphic representations, coniveau filtration or Brauer--Manin obstruction. The development therefore checks the combinatorial, algebraic and arithmetic content of the arguments. Every geometric or arithmetic input is an explicit hypothesis, usually a field of a structure, and no axioms beyond the three standard ones of Lean are used. A conditional theorem in this development certifies a deduction. It does not certify its inputs.

Hypothesis~\ref{hyp:S} is taken in the form recorded by Tau Ceti, which coincides with the statement proved in the Lean library accompanying \cite{schanuel}. That library also proves several of the statements behind Hypotheses~\ref{hyp:L} and~\ref{hyp:G}. Because of its size and its different Lean version it is not imported, and those hypotheses enter through their abstract consequences.

{\small
\renewcommand{\arraystretch}{1.2}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.2\linewidth}>{\raggedright\arraybackslash}p{.4\linewidth}>{\raggedright\arraybackslash}p{.34\linewidth}@{}}
\toprule
Result & Checked in Lean & Assumed\\
\midrule
\endhead
Def.~\ref{def:abundant}, Lem.~\ref{lem:blocks}, \ref{lem:closure} & Properties of abundant sets; the detector criterion; splitting into blocks; closure under tensor operations. & No inputs.\\
Thm.~\ref{thm:abundant}, Cor.~\ref{cor:read}, Thm.~\ref{thm:tannaka} & Abundance of the ordinary primes; minima in each window; propagation to all generated representations. & Hyp.~\ref{hyp:E}, \ref{hyp:D}; Lem.~\ref{lem:nh}; the link from traces to slopes.\\
Prop.~\ref{prop:gord}, Cor.~\ref{cor:max} & The convexity argument; \(\mu_\tau\) as greatest element in each window. & Lem.~\ref{lem:dom}; Thm.~\ref{thm:tannaka}.\\
Prop.~\ref{prop:exposed} & Integrality of the minima and of exposed lists; existence of an exposed list. & Hyp.~\ref{hyp:D} for the twisted characters.\\
Thm.~\ref{thm:kottwitz}, Cor.~\ref{cor:minuscule}, Prop.~\ref{prop:blind} & Integrality of the coefficients; minimality of minuscule coweights; the averaged inequality. & The earlier steps of Thm.~\ref{thm:kottwitz}; its conclusion for Cor.~\ref{cor:minuscule}.\\
Lem.~\ref{lem:transc}, \ref{lem:sq}, Thm.~\ref{thm:convA} & The transcendence count; independence of square roots; the parity criterion; all cases of Thm.~\ref{thm:convA}. & Hyp.~\ref{hyp:S} or Waldschmidt's theorem; the shape of the values; nonvanishing.\\
Thm.~\ref{thm:convB}, \ref{thm:convC} & The \(d\)-th power trick; the reduction to adjoint pieces in an abstract model. & Hyp.~\ref{hyp:L}, \ref{hyp:G}.\\
Thm.~\ref{thm:probe}--\ref{thm:probeB} & Adjunction and partial trace; the inclusions; the exactness criterion; the some/every criterion. & Properties of effective weight; lifting of Hodge morphisms; semisimplicity.\\
Thm.~\ref{thm:lefprobe}, Prop.~\ref{prop:calc} & Weights and neighbours for \(\GL\) and \(\mathrm{Sp}\); the closure construction; the value \(4\). & The Pieri rule; properties of tensor products for \(\GL_8\).\\
Thm.~\ref{thm:s2}, \ref{thm:slope} & The identities in (b)--(d); the dimension \(m\) and its examples; the slope \(m/(m+1)\). & Global pole bounds; the Wronskian inequality; the upper bound.\\
Thm.~\ref{thm:brauer}, Prop.~\ref{prop:converse}, Lem.~\ref{lem:adm} & The design over double cosets; the local and Brauer equivalences; monotonicity of survival. & Exact local control; corestriction; survival of the chosen lifts; Lem.~\ref{lem:marks}.\\
\S\ref{sec:example}, Lem.~\ref{lem:rule}, \ref{lem:interp}, Thm.~\ref{thm:tower} & The example; the parity rule; interpolation; the combinatorial content of Thm.~\ref{thm:tower}. & No inputs.\\
\S\ref{sec:stages} & Agreement of the two tests in product ambients; cancellation; the table of four stages. & The geometric inputs of \S\ref{sec:stages}.\\
Thm.~\ref{thm:gadget} & Local evaluation; global divisibility. & Properties of \(R(A)\); existence of global points.\\
Thm.~\ref{thm:index}, Cor.~\ref{cor:indextower}, \ref{cor:hidden}, Rem.~\ref{rem:persist} & Necessity; \(J=I\); the sandwich argument; the shape along the tower; the arithmetic of the hidden pair. & Thm.~\ref{thm:gadget}; the geometric lemma of \cite{geocuts}.\\
Thm.~\ref{thm:flat}, Cor.~\ref{cor:flat} & The numerical assembly and the deductions in a semisimple setting. & Euler--Poincaré, Hodge symmetry, Fujita, Riemann--Roch, Bloch--Srinivas.\\\bottomrule
\end{longtable}}

Corollaries~\ref{cor:var}, \ref{cor:aut}, \ref{cor:quat}, \ref{cor:unmarked}, Propositions~\ref{prop:nocancel}, \ref{prop:class}, \ref{prop:surface} and Lemmas~\ref{lem:nu}, \ref{lem:intslopes}, \ref{lem:support}, \ref{lem:chatelet}, \ref{lem:auxpt} are not formalized, and the clause on rational points in Theorem~\ref{thm:brauer} is not modelled. A \href{\repourl/blob/main/PROOF_MAP.md}{proof map} links each numbered item to its Lean declarations, and a \href{\repourl/blob/main/INPUTS.md}{list of inputs} records the hypotheses.

Eight self-contained statements are also exposed as independent targets for Lean's Comparator: the detector criterion of \S\ref{sec:ordinary}, minimality of minuscule coweights, independence of square roots in distinct classes, the doubled order of contact for involutions, Lemmas~\ref{lem:rule} and~\ref{lem:interp}, the computation of monotone functions by parity, and the realization of admissible index patterns on a subgroup lattice.

The formalization exposed a gap in an earlier proof of Lemma~\ref{lem:transc}(b), which asserted that all the exponents \(z_{jl}\) are rationally independent. The present proof restricts to a set of primes whose logarithms are algebraically independent over the field generated by the frequencies, and gives the same bound. Proposition~\ref{prop:calc} now states the parity condition on the bounds \(b_i\), an unused hypothesis was removed from Lemma~\ref{lem:interp}, and a few other sentences were made more explicit.

\subsection{Contributions and use of AI}

Aditya Bhattad supplied the source manuscripts and notes \cite{p2,p3,adv,thr}, set the direction of the project and requested its preparation for deposit. Those manuscripts and notes were written in January 2027 by AI research agents in a workspace he directed.

Grok~5, working as an agent in Grok Build, selected the specific questions, found and proved the results of this paper, searched the literature, wrote the text, the detailed notes and the numerical checks, and designed and wrote the Lean formalization. No independent human verification of the proofs or of their correspondence with the Lean statements is claimed.

\end{document}